\documentclass[10pt]{article}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.1in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An Integrality Gap of 42/23 for the Configuration LP of Restricted Assignment},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\CLP}{\mathrm{OPT}_{\mathrm{CLP}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\he}{\eta}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cS}{\mathsf{S}}
\newcommand{\cLa}{\mathsf{L_1}}
\newcommand{\cLb}{\mathsf{L_2}}
\newcommand{\cLk}{\mathsf{L}_k}
\newcommand{\cH}{\mathsf{H}}
\newcommand{\cB}{\mathsf{B}}
\newcommand{\lab}[1]{\textup{\textsf{#1}}}

\newcommand{\thS}{\theta_{\mathsf S}}
\newcommand{\tha}{\theta_1}
\newcommand{\thb}{\theta_2}
\newcommand{\thk}{\theta_k}
\newcommand{\Rh}{R_{\mathrm{huge}}}
\newcommand{\wh}{w_{\mathrm{huge}}}
\newcommand{\cbar}{c_B}
\newcommand{\Kup}{K_{\mathrm{up}}}
\newcommand{\tBF}{t_{\mathsf{BF}}}
\newcommand{\tBa}{t_{\mathsf{B1}}}
\newcommand{\tBb}{t_{\mathsf{B2}}}
\newcommand{\tBk}{t_{\mathsf{B}k}}
\newcommand{\tH}{t_{\mathsf{H}}}
\newcommand{\tHF}{t_{\mathsf{HF}}}
\newcommand{\sS}{s_{\mathsf{S}}}

\newcommand{\tr}[3]{\tau^{#1}_{#2}(#3)}
\newcommand{\trc}[2]{\tau^{#1}_{#2}}
\newcommand{\tot}[2]{\lambda^{#1}_{#2}}

\newcommand{\NH}{N_{\mathsf H}}
\newcommand{\Na}{N_1}
\newcommand{\Nb}{N_2}
\newcommand{\Nk}{N_k}
\newcommand{\hF}{\widehat F}
\newcommand{\hNa}{\widehat N_1}
\newcommand{\hNb}{\widehat N_2}
\newcommand{\hNk}{\widehat N_k}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\poly}{poly}

\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\title{\Large\bfseries An Integrality Gap of $42/23$ for the\\ Configuration LP of Restricted Assignment}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 90B35, 68W25; Secondary 90C05. A pure-kernel Lean~4.36.0 formalization of Theorem~\ref{thm:main}(i) (\texttt{lean4/}, $17$ files, $14{,}272$ lines, zero \texttt{sorry}) and a standalone exact-arithmetic verifier (\texttt{verify\_42\_23.py}) are available at \url{https://github.com/Civitasmass/restricted-assignment-gap-42-23}.}\\
\normalsize Independent Researcher}
\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
In the restricted assignment problem each job $j$ has a processing time $p_j>0$ and a nonempty set of machines on which it may run, and the goal is to minimize the makespan. Jansen and Rohwedder proved that the integrality gap of the configuration LP for this problem is at most $11/6$, and showed that their analysis cannot be improved by adjusting its constants. We prove that every finite instance satisfies $\OPT \le (42/23)\,\CLP = (11/6-1/138)\,\CLP$, for arbitrary positive real processing times and arbitrary eligibility sets. The proof is a local search that closes machines at four nested levels, each banning a different range of job sizes. In the situation that limits the earlier analysis, the weakest level bans only jobs larger than about $0.43$ times the LP optimum, which lowers the dual value that the two machines involved must cover. The search is purely combinatorial and uses the LP only in its analysis. For every fixed rational $0<\eps<1/3$ it yields a deterministic approximation algorithm with factor $(84+\eps)/46$, for example $8401/4600$ when $\eps=1/100$, running in time $n^{O_\eps(\log n)}\cdot\poly(|\cI|)$. The proof of the $42/23$ integrality gap bound is formally verified in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Makespan minimization on unrelated parallel machines is a central problem in approximation algorithms. The $2$-approximation of Lenstra, Shmoys and Tardos~\cite{LenstraShmoysTardos1990} remains the best known polynomial-time guarantee, and the same paper shows that no factor below $3/2$ is possible unless $\mathrm{P}=\mathrm{NP}$. Narrowing this interval is a well-known open problem~\cite{SchuurmanWoeginger1999,WilliamsonShmoys2011}.

Much of the progress since then concerns the \emph{restricted assignment} problem. An instance $\cI$ consists of a finite set $M$ of machines and a finite set $J$ of jobs. Each job $j\in J$ has a size $p_j>0$ and a nonempty set $E_j\subseteq M$ of eligible machines. A schedule assigns each job to one eligible machine, and $\OPT$ denotes the minimum makespan, that is, the minimum over all schedules of the largest total size assigned to one machine.

The main tool is the \emph{configuration LP}. For a target $D>0$ and a machine $i$, let $\cC_i(D)$ be the family of all sets $C\subseteq J$ of jobs eligible on $i$ with $p(C):=\sum_{j\in C}p_j\le D$. The LP asks for $x_{iC}\ge 0$ such that
\begin{equation}\label{eq:clp}
  \sum_{C\in\cC_i(D)} x_{iC}\le 1 \quad (i\in M), \qquad
  \sum_{i\in M}\ \sum_{C\in\cC_i(D):\, j\in C} x_{iC}\ge 1 \quad (j\in J).
\end{equation}
We write $\CLP$ for the least $D$ for which~\eqref{eq:clp} is feasible. For nonempty $J$ this minimum is attained and positive: the families $\cC_i(D)$ change only at finitely many subset sums, each constraint $p(C)\le D$ is non-strict, and the LP is feasible for $D=p(J)$. If $J=\emptyset$ we set $\OPT=\CLP=0$.

Svensson~\cite{Svensson2012} proved that $\OPT\le(33/17)\CLP$ by analyzing a local search through LP duality. Jansen and Rohwedder~\cite{JansenRohwedder2017} simplified the argument and improved the bound to $11/6$, and later turned it into a quasi-polynomial-time $(11/6+\eps)$-approximation~\cite{JansenRohwedder2020}. They also exhibited a two-machine situation in which their accounting requires the factor $11/6$, and concluded that changing the constants of their proof cannot help~\cite[Section~4]{JansenRohwedder2017}.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $\cI$ be any finite instance of restricted assignment, with arbitrary real sizes $p_j>0$ and arbitrary nonempty eligibility sets $E_j\subseteq M$.
\begin{enumerate}[label=(\roman*)]
\item $\displaystyle \OPT\ \le\ \frac{42}{23}\,\CLP\ =\ \Bigl(\frac{11}{6}-\frac{1}{138}\Bigr)\CLP.$
\item Suppose the sizes are rational and let $0<\eps<1/3$ be a fixed rational. There is a deterministic algorithm that computes a schedule of makespan at most
\[
  \frac{84+\eps}{46}\,\CLP
\]
in time $n^{O_\eps(\log n)}\cdot\poly(|\cI|)$, where $n=|M|+|J|+2$ and $|\cI|$ is the bit length of the input. The algorithm does not solve the configuration LP and receives no LP solution. With a geometric search over target values, the number of arithmetic operations is $n^{O_\eps(\log n)}$.
\end{enumerate}
\end{theorem}

For $\eps=1/100$ the factor in (ii) is $8401/4600=11/6-97/13800\approx 1.826304$. The analysis in fact applies to every $0\le\eps\le 1$; the factor $(84+\eps)/46$ is smaller than $11/6$ exactly when $\eps<1/3$. Since $\CLP\le\OPT$, the same guarantee holds relative to $\OPT$. No assumption is made on the sizes or on how eligibility sets overlap. In particular, jobs of sizes $D/3$, $D/2$ and $D$ may all be eligible on the same machines. Because the configuration LP can be solved within any factor $1+\delta$ in polynomial time~\cite{BansalSviridenko2006}, part (i) also gives a polynomial-time $(42/23+\delta)$-estimation algorithm.

Both parts come from one search procedure, run with $\eps=0$ for (i) and with $\eps>0$ for (ii). Its outer structure follows Jansen and Rohwedder~\cite{JansenRohwedder2020}: at most one very large job per machine, chains of such jobs moved in one step, layered growth of the set of candidate moves, greedy selection of candidate moves that each have a private partner machine, and a lexicographic potential. The new ingredients are four nested levels at which a machine can be closed, a piecewise-linear pricing of large jobs together with a machine-dependent dual bound, and a reservation mechanism that lets a machine be reused after it has already paid for an earlier move.

\subsection{Related work}

For instances with two job sizes, Chakrabarty, Khanna and Li~\cite{ChakrabartyKhannaLi2015} gave a polynomial-time $(2-\delta)$-approximation for the case of one large and one small size, Annamalai~\cite{Annamalai2019} improved the guarantee in that case, and Jansen, Land and Maack~\cite{JansenLandMaack2016} bounded the integrality gap of the configuration LP by $5/3$. The classical lower bound on the gap is $3/2$~\cite{JansenLandMaack2016,JansenRohwedder2017}; a recent preprint of Jansen~\cite{Jansen2027clp} announces a lower bound tending to $27/16$. When every job has at most two eligible machines (graph balancing), Ebenlendr, Kr{\v c}{\'a}l and Sgall~\cite{EbenlendrKrcalSgall2014} obtained a $1.75$-approximation, Jansen and Rohwedder~\cite{JansenRohwedder2019} proved a non-constructive bound of $1.749$ on the gap of the configuration LP (see also Huang and Ott~\cite{HuangOtt2016}), and a recent preprint of Jansen~\cite{Jansen2027gb} announces a strongly polynomial $5/3$-approximation. For general unrelated machines the gap of the configuration LP approaches $2$~\cite{VerschaeWiese2014}.

The technique of bounding the search depth by a logarithmic number of layers was introduced by Pol{\'a}{\v c}ek and Svensson~\cite{PolacekSvensson2016} for restricted max-min fair allocation, the maximization counterpart of our problem. Polynomial-time algorithms for that problem were later found by Annamalai, Kalaitzis and Svensson~\cite{AnnamalaiKalaitzisSvensson2017} and by Davies, Rothvoss and Zhang~\cite{DaviesRothvossZhang2020}.

\section{Overview}\label{sec:overview}

\paragraph{The framework.}
Fix a target $D$ for which the LP is feasible and a limit $T=(1+R)D$. The search inserts jobs one at a time. To place a job it grows a set of candidate moves. When a job $j$ cannot move to a machine $i$ because $i$ is too full, the search may \emph{close} $i$: further arrivals at $i$ are banned and the jobs on $i$ are activated, so that they look for room elsewhere. The analysis assigns prices to the activated jobs and to jobs that have nowhere else to go. If no move is found, the prices on the closed machines must exceed what the LP can collect from configurations that avoid the current candidate moves. This is a dual certificate that the LP is infeasible, so on a feasible target a move is always found.

\paragraph{The obstruction at $11/6$.}
Normalize $D=1$. Jansen and Rohwedder~\cite{JansenRohwedder2017} distinguish small jobs ($p_j\le 1/2$) from big jobs and cap the price of a big job at $R$: a job of size $1$ that is refused by a machine holding slightly more than $R$ of immovable small jobs must be paid for by those small jobs. Now let a job of size $1$ ask to enter a machine $X$ of load slightly above $R$, and let a job of size $1/2$ on $X$ ask to enter a machine $Y$ that holds a job of size $1$ and slightly more than $R-1/2$ of other load. Both machines are closed and each must cover the price $1$ of an arbitrary configuration. Their combined price is at most $R+(R-\tfrac12)+R$, so $2\le 3R-\tfrac12$, that is, $R\ge 5/6$.

\paragraph{Lowering the requirement.}
The assumption we drop is that both machines must cover $1$. Take $R=19/23$ and, from here on, measure sizes in units of $D/46$, so that $D=46$, $T=84$ and the slack is $r=38$. Consider the analogous situation with jobs of sizes $23$, $46/3$ and $46$ (one half, one third and one): $X$ holds a movable job of size $23$ and an immovable job of size $46/3$, and $Y$ holds a job of size $46$ and an immovable job of size $46/3$. A request of size $46$ at $X$ fails, and so does the move of the half from $X$ to $Y$.

Suppose we closed $X$ and $Y$ for every job larger than, say, a quarter of $D$, and priced jobs of size one third at their full size. Then a configuration of three such jobs would have price $46$ at either machine, while the residents are worth at most $23+46/3+38+46/3<92$. Discounting jobs near one third reduces both sides of this comparison.

Instead, our weakest level of closure bans only jobs larger than $20$. Smaller jobs carry a price in a configuration at $X$ or $Y$ only if they are immovable residents of that machine. Jobs in $(20,23]$ are discounted by $1$ and large jobs by up to $2$, so that a configuration avoiding the current candidate moves has price at most $44$ when the immovable load is moderate. In the example the residents of $X$ are worth $22+\tfrac{46}{3}$ and those of $Y$ are worth $36+\tfrac{46}{3}$, together $\frac{266}{3}>88$. A transfer of $7$ from $Y$ to $X$ leaves each with $\frac{133}{3}>44$. If instead the job of size $46/3$ on $Y$ has another destination, the search closes $Y$ completely and recruits a third machine to share the cost.

\paragraph{Reuse.}
A machine such as $Y$ that was closed only weakly remains open to smaller jobs and still owes its transfer of $7$. Later, another large request may try to push a job of size between $11$ and $19$ onto $Y$. Refusing a job of size $19$ certifies a price of only $55$ on $Y$, which cannot pay $46+7+9$. We handle this in three ways. All destinations of the jobs that a large request wants to displace are reserved together as a \emph{group} and closed completely, so that none of them can be charged again. One member, the \emph{pivot}, pays. If the pivot is a previously used machine like $Y$, it is admitted only when its committed load is below $64$. Then either some small job on the pivot has a further destination, which contributes $10$, or the pivot holds an additional medium job that was not counted when it was first closed, and this job pays for the difference.

\paragraph{Why four levels.}
The class $(20,23]$ is chosen so that two of its jobs exceed $r=38$; a machine like $X$ then loses at most $1$ in discounts on a load of $r$. Jobs between $11$ and $20$ are split once more at $19$. A pivot that refuses a job of size at most $20$ has price at least $54$ and can pay $8=46-38$, so the machine it supports must lose nothing. This holds when that machine contains a job larger than $19$, because such a job together with any discounted job exceeds $r+1$. A pivot that refuses a job of size at most $19$ has price at least $55$ and can pay $9$. The supported machine may then lose $1$, and the plateau in our price function ensures that a load of $38$ containing at least $11$ units of undiscounted jobs loses no more than that. Jobs of size at most $11$ are handled as in the classical scheme. Each of these ranges has its own level of closure, and the levels are nested.

\paragraph{Organization.}
Section~\ref{sec:prelim} fixes the parameters and the state of the search, and Section~\ref{sec:alg} describes one phase. Section~\ref{sec:prices} proves that the closed machines cover their dual bounds. Section~\ref{sec:mass} treats the remaining machines and bounds the number of phases. Section~\ref{sec:replay} shows that successive searches make progress, and Section~\ref{sec:time} completes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:verif} describes accompanying computational checks.

\section{Parameters and search state}\label{sec:prelim}

Throughout Sections~\ref{sec:prelim}--\ref{sec:replay} we fix a target $D>0$ with $p_j\le D$ for all $j$ and a slack parameter $0\le\eps\le 1$. All sizes are expressed in units of $D/46$, so $0<p_j\le 46$. The load limit is $T=84+\eps$, and we write $r=T-46=38+\eps$ and $\he=\eps/2$ throughout. In Sections~\ref{sec:prices} and~\ref{sec:mass} we assume that~\eqref{eq:clp} is feasible for $D$.

\subsection{Classes and parameters}

Jobs fall into five classes according to the cutoffs $\thS=11+\he$, $\tha=19+\he$, $\thb=20+\he$ and $23$. Big jobs larger than $\Rh=38+\he$ are called \emph{huge}; the other big jobs are \emph{ordinary}. We refer to jobs of the classes $\cS$, $\cLa$, $\cLb$ collectively as \emph{light} jobs. Table~\ref{tab:classes} lists the classes together with the prices used in the analysis, and Table~\ref{tab:params} lists the remaining parameters. The parameters of Table~\ref{tab:params} and the positive transfers of Table~\ref{tab:transfers} depend affinely on $\eps$, whereas the cutoff $23$ is fixed. Note that $\Rh\le r$ and $r-\thS=\cbar+1$.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Class & Size range & Price $w(p)$ & Banned on machines in \\
\midrule
$\cS$ & $(0,\ \thS]$ & $p$ & $F$ \\
$\cLa$ & $(\thS,\ \tha]$ & $p$ & $\Na$ \\
$\cLb$ & $(\tha,\ \thb]$ & $p$ & $\Nb$ \\
$\cH$ & $(\thb,\ 23]$ & $p-1$ & $\NH$ \\
$\cB$, ordinary & $(23,\ \Rh]$ & $\max\{\min(p-1,\cbar),\ p-2\}$ & $\NH$ \\
$\cB$, huge & $(\Rh,\ 46]$ & $\wh=\Rh-2$ & $\NH$ \\
\bottomrule
\end{tabular}
\caption{Job classes, prices, and the set of machines on which arrivals of each class are banned.}\label{tab:classes}
\end{table}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Symbol & Value & At $\eps=0$ & Meaning \\
\midrule
$\he$ & $\eps/2$ & $0$ & half the slack parameter \\
$T$ & $84+\eps$ & $84$ & load limit \\
$r$ & $38+\eps$ & $38$ & $T-46$ \\
$\thS,\ \tha,\ \thb$ & $11+\he,\ 19+\he,\ 20+\he$ & $11,\ 19,\ 20$ & upper cutoffs of $\cS,\ \cLa,\ \cLb$ \\
$\Rh$ & $38+\he$ & $38$ & huge jobs are larger than $\Rh$ \\
$\cbar$ & $26+\he$ & $26$ & plateau of the price of big jobs \\
$\wh$ & $36+\he$ & $36$ & price of a huge job \\
$\Kup$ & $64+\he$ & $64$ & promotion threshold $T-\thb$ \\
\bottomrule
\end{tabular}
\caption{Parameters in units of $D/46$. The transfers are listed in Table~\ref{tab:transfers}.}\label{tab:params}
\end{table}

\subsection{Assignments, insertions and builds}

A partial assignment is \emph{valid} if every assigned job is on an eligible machine, every machine has load at most $T$, and every machine holds at most one huge job. The jobs currently assigned to $i$ are its \emph{residents}. For a resident $j$ of $i$, the machines in $E_j\setminus\{i\}$ are its \emph{alternatives}.

The search starts from the empty assignment and inserts the jobs one by one in a fixed order. During an insertion the job being inserted is the \emph{root}; jobs not yet inserted are ignored. A \emph{build} keeps the assignment fixed and looks for a move, which is either the relocation of a single job or a path of big jobs (Step~1 below). The move is executed. If it placed the root, the insertion ends; otherwise a new build starts. The only information passed from one build to the next build of the same insertion is the list of acceptances of each greedy scan, used to order the offers.

We fix total orders on jobs, on machines and on pairs $(j,i)$. Whenever the description allows a choice among several fitting moves, the first in this order is taken. The ordinary big jobs are moreover ranked $1,2,\dots$ in increasing order of (size, identifier).

\subsection{Marks, bans and requests}

A build starts with only the root active and with no bans. Activations and bans persist until the end of the build. The build maintains four nested sets of machines
\[
  F\subseteq \Na\subseteq \Nb\subseteq \NH .
\]
A machine receives a \emph{mark} of one of four levels. A \emph{full} mark adds it to all four sets, a \emph{level-1} mark to $\Na,\Nb,\NH$, a \emph{level-2} mark to $\Nb,\NH$, and a \emph{high} mark to $\NH$. On a machine in the set associated with a class in Table~\ref{tab:classes}, all arrivals of that class are banned and all residents of that class are active. A machine may later be upgraded to a stronger mark. Each mark carries a label that records the step in which it was given. Machines outside $\NH$ are \emph{unmarked}. Three further kinds of bans, the leap, pair and rank bans, concern only big jobs and are introduced in Steps~1 and~8.

A \emph{request} is a pair $(j,i)$ such that $j$ is active, $i\in E_j$, $i$ is not the current machine of $j$, and $(j,i)$ is not banned.

\subsection{Loads}

A resident $j$ of $i$ is \emph{trapped relative to} a set $G\subseteq M$ if $E_j\setminus\{i\}\subseteq G$. In particular a job with $|E_j|=1$ is trapped relative to every set. For a class $c\in\{\cS,1,2,\cH\}$, where $1$ and $2$ abbreviate $\cLa$ and $\cLb$, let $\tr{c}{i}{G}$ be the total size of the residents of $i$ in class $c$ that are trapped relative to $G$, and let $\tot{c}{i}$ be the total size of all residents of $i$ in class $c$. Without an argument, $\trc{c}{i}$ refers to the current banning set of class $c$, so $\trc{\cS}{i}=\tr{\cS}{i}{F}$, $\trc{1}{i}=\tr{1}{i}{\Na}$, $\trc{2}{i}=\tr{2}{i}{\Nb}$ and $\trc{\cH}{i}=\tr{\cH}{i}{\NH}$. Further,
\begin{itemize}
\item $v_i$ is the total size of the non-huge residents of $i$, and $b_i$ that of its ordinary big residents;
\item $e_i=46$ if $i$ holds a huge job and $e_i=0$ otherwise; we call $v_i+e_i$ the \emph{virtual load} of $i$;
\item $d_i(G_0,G_1,G_2)=\tr{\cS}{i}{G_0}+\tr{1}{i}{G_1}+\tr{2}{i}{G_2}$ is the trapped light load;
\item $K_i(G_0,G_1,G_2)=d_i(G_0,G_1,G_2)+\tot{\cH}{i}+b_i+e_i$ is the \emph{core} of $i$.
\end{itemize}
Again $d_i$ and $K_i$ without arguments refer to $(F,\Na,\Nb)$. All these quantities are nondecreasing in the sets.

A move of a job $j$ outside class $\cB$ to $i$ \emph{fits} if $v_i+e_i+p_j\le T$. Charging a full $46$ for a huge resident keeps the non-huge load on such a machine small after an arrival, which preserves earlier path tests (Section~\ref{sec:replay}). Moves of big jobs use the test of Step~1.

\section{The search}\label{sec:alg}

A build proceeds in phases $0,1,2,\dots$, each consisting of Steps~1--8 below. As soon as a move is returned, the build ends. When a substep both marks machines and returns a move, the candidate moves are tested against the bans in force before that substep. Table~\ref{tab:steps} summarizes the steps.

\subsection{Step 1: paths of big jobs}

Start a breadth-first search from all active big jobs. From a job $j$ follow every request $(j,i)$ with $v_i+p_j\le T$. If $i$ holds no huge job, return the path that led to $(j,i)$. Otherwise $i$ becomes a \emph{leap destination}: ban all big arrivals at $i$, activate its huge resident $g$, record $(j,i)$ as the predecessor of $g$, and continue the search from $g$. Because of the immediate ban each machine is entered at most once, and a machine whose huge resident was already active cannot be entered.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Step & Offers considered & Residents sent on & Marks given \\
\midrule
1 & active $\cB$ jobs & huge residents on the way & leap bans \\
2 & $U_{\cB}$; then $U_{\cS}$ and passed $\cS$ & $\cS$ & \lab{BF}; \lab{SF} \\
3 & $U_1$; then $U_2$ & --- & \lab{LF1}; \lab{LF2} \\
4a & $U_{\cB}$ & $\cLa$, then $\cS$ from the group & \lab{B1}, \lab{WF1}, \lab{SF}, \lab{upF1} \\
4b & $U_{\cB}$ & $\cLb$, then $\cS$ from the group & \lab{B2}, \lab{WF2}, \lab{SF}, \lab{upF2} \\
5 & $U_{\cB}$ & $\cH$ & \lab{BH} \\
6 & $U_{\cH}$ and passed $\cH$ & $\cS,\cLa,\cLb$ & \lab{HF}; \lab{SF}, \lab{LF1}, \lab{LF2} \\
7 & remaining offers of Step 6 & --- & \lab{HH}; \lab{richF} \\
8 & remaining $U_{\cB}$ & a prefix of ordinary big jobs & pair and rank bans \\
\bottomrule
\end{tabular}
\caption{The steps of one phase. Labels ending in \lab{F}, \lab{F1} or \lab{F2} denote full marks, \lab{B1} a level-1 mark, \lab{B2} a level-2 mark, and \lab{BH}, \lab{HH} high marks.}\label{tab:steps}
\end{table}

A returned path $j_0,i_1,j_1,\dots,i_t$ is executed backwards, moving $j_{t-1}$ to $i_t$ first. The machines $i_1,\dots,i_t$ are distinct. Each $i_s$ with $s<t$ exchanges its huge resident for $j_{s-1}$, and $i_t$ had no huge job, so the result is valid. The machine $i_t$ may coincide with the origin of $j_0$; the departure of $j_0$ only lowers its load. The first job $j_0$ was active before this step. It cannot be a huge job activated by Step~1 of an earlier phase: all feasible requests of such a job were explored when it was activated, the assignment has not changed since, and bans only accumulate.

If no path is found, let the \emph{frontier} $U$ be the set of all current requests, partitioned by class into $U_{\cS},U_1,U_2,U_{\cH},U_{\cB}$. Every $(j,i)\in U_{\cB}$ satisfies $v_i+p_j>T$. We call this moment the \emph{inspection} of the phase.

\subsection{Scans and batches}

\paragraph{Replay order.}
Each greedy scan (the scans \lab{BF}, \lab{BH}, \lab{HF} and the group scans of Step~4) remembers the ordered list of offers it accepted. The same scan in the same phase of the next build first attempts the offers on that list, in the same order, skipping those that are no longer available, and then attempts the other offers in the fixed order. In the first build of an insertion the lists are empty.

\paragraph{Ordinary scans.}
The scans \lab{BF}, \lab{BH} and \lab{HF} share one template, with the parameters in Table~\ref{tab:scans}. Keep a temporary set $\Gamma\subseteq M$, initially empty, which does not affect the actual marks. For an offer $(j,i)$, skip it if $i\in\NH\cup\Gamma$. Otherwise accept it if the base of $i$ plus $p_j$ is at most $T$. Upon acceptance, let the \emph{outgoing pairs} be all pairs $(a,u)$ where $a$ is a resident of $i$ in one of the classes sent on, $u$ is an alternative of $a$, and $(a,u)$ is not banned under the actual marks. If some outgoing pair leads outside $\Gamma$, choose one such pair $(a,u)$ as the \emph{witness pair}; any choice is allowed, and $u$ is the \emph{witness} of $i$. Then add $i$ and the targets of all outgoing pairs to $\Gamma$.

After all offers have been attempted, mark every accepted target and give it the label of the scan. For \lab{HF}, if an accepted offer fits, return that move. Otherwise pass on all outgoing pairs whose targets were not accepted in this scan.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Scan & Offers & Base of target $i$ & Sent on & Mark \\
\midrule
\lab{BF} & $U_{\cB}$ & $\tr{\cS}{i}{F\cup\Gamma}+\tot{1}{i}+\tot{2}{i}+\tot{\cH}{i}+b_i$ & $\cS$ & full \\
\lab{BH} & $U_{\cB}$ & $d_i+\tr{\cH}{i}{\NH\cup\Gamma}+b_i$ & $\cH$ & high \\
\lab{HF} & $V$ & $K_i(F\cup\Gamma,\ \Na\cup\Gamma,\ \Nb\cup\Gamma)$ & $\cS,\cLa,\cLb$ & full \\
\bottomrule
\end{tabular}
\caption{The three ordinary scans. An offer $(j,i)$ is accepted if the base plus $p_j$ is at most $T$.}\label{tab:scans}
\end{table}

\paragraph{Full batches.}
A \emph{full batch} on a set of light offers discards the banned pairs, gives every remaining target a full mark, and returns a fitting remaining offer if there is one. A target receives the label \lab{SF} if at least one of its remaining offers is an $\cS$ job, otherwise \lab{LF1} if at least one is an $\cLa$ job, and otherwise \lab{LF2}. This priority $\lab{SF}>\lab{LF1}>\lab{LF2}$ means that the label records the smallest class offered to the target.

\subsection{Steps 2 and 3: direct arrivals}

In Step~2 run the scan \lab{BF} on $U_{\cB}$ and then a full batch on the union of $U_{\cS}$ and the passed pairs. In Step~3 run a full batch on $U_1$ and then a full batch on $U_2$.

\begin{lemma}[Postcondition of Step 2]\label{lem:post2}
After Step~2, every $(j,i)\in U_{\cB}$ with $i\notin\NH$ satisfies
\begin{equation}\label{eq:post2}
  \trc{\cS}{i}+\tot{1}{i}+\tot{2}{i}+\tot{\cH}{i}+b_i+p_j>T .
\end{equation}
\end{lemma}
\begin{proof}
Every machine in the final set $\Gamma$ of the scan is now in $F$. Hence $i$ was never skipped because of $\Gamma$, and its test failed. The left side of~\eqref{eq:post2} is at least the value tested.
\end{proof}

\subsection{Steps 4a and 4b: groups}

Steps~4a and~4b run the same procedure for $k=1$ and $k=2$, respectively. It tries to make room for a big job on a machine $X$ by sending residents of class $\cLk$ to a group $W$ of \emph{supports}.

\paragraph{Preparation.}
Freeze the current sets $\hF=F$, $\hNa=\Na$, $\hNb=\Nb$, and let
\[
  A_k=\{u\in M : u \text{ currently carries the label } \lab{HH}\},
\]
the set of \emph{all} machines that received a high mark in Step~7 of an earlier phase and have not been upgraded since. We call them \emph{old \lab{HH}} machines. Initialize temporary sets $P=\hF$ and $Q=\hNk$; they predict $F$ and $\Nk$ after the step and always satisfy $P\subseteq Q$. Write $\widehat K_u(P)=K_u(P,\hNa,\hNb)$.

\paragraph{Attempting an offer.}
An offer $(j,X)\in U_{\cB}$ is skipped if $X\in\NH\cup Q$. Otherwise, for each resident $a$ of $X$ in class $\cLk$, its \emph{retained supports} are the alternatives $u$ of $a$ such that
\begin{equation}\label{eq:support}
  u\notin Q \qquad\text{and}\qquad \bigl(u\notin A_k \ \text{ or }\ \widehat K_u(P)<\Kup\bigr).
\end{equation}
When the offer is attempted during replay, only supports in the set $W$ stored with that acceptance are retained. Let $W$ be the union of the retained supports, and let $L_X$ be the set of $\cLk$ residents of $X$ that have no retained support. Accept $(j,X)$ if and only if
\begin{align}
  k=1:&\quad \tr{\cS}{X}{\hF}+p(L_X)+\tot{2}{X}+\tot{\cH}{X}+b_X+p_j\le T, \label{eq:acc1}\\
  k=2:&\quad \tr{\cS}{X}{\hF}+\tr{1}{X}{\hNa}+p(L_X)+\tot{\cH}{X}+b_X+p_j\le T. \label{eq:acc2}
\end{align}
If $W$ were empty, the left side would include all $\cLk$ residents of $X$ and would exceed $T$ by~\eqref{eq:post2} for $k=1$ and by~\eqref{eq:post4a} below for $k=2$. (The frozen sets contain the sets to which those inequalities refer.) So $W\neq\emptyset$.

Upon acceptance store $(j,X,W)$ together with the pairs $(a,u)$ from $\cLk$ residents to their retained supports. The \emph{pivot} $\pi$ of the group is the first machine of $W$ in the fixed order of machines. Let the \emph{small neighborhood} of the group be the set of all alternatives outside $\hF$ of all $\cS$ residents of machines in $W$. If $\pi\in A_k$ and some $\cS$ resident of $\pi$ has an alternative outside the current $P$, choose any one such alternative as the \emph{small partner} of $\pi$. Finally add $W$ and the small neighborhood to $P$, and add the new $P$ and $X$ to $Q$.

Consequently the groups of one scan are pairwise disjoint and contain no selected $X$, no later group meets the small neighborhood of an earlier one, and the small partners are distinct. A small partner lies either in the same group, where it differs from the pivot, or outside all groups of the scan; in the latter case it may be a selected $X$.

The scan first replays the stored acceptances and then makes a fresh pass over \emph{all} of $U_{\cB}$ in the fixed order, without restricting supports.

\paragraph{Execution.}
Perform the following four substeps.
\begin{enumerate}[label=(\roman*)]
\item Give each selected $X$ a level-$k$ mark with label $\lab{B}k$. If some stored pair $(a,u)$ fits, return it.
\item Give every machine in every group a full mark with label $\lab{WF}k$. If some $\cS$ resident of a pivot fits on another member of the same group, return that move. No other move inside a group is allowed.
\item Run a full batch on all pairs from $\cS$ residents of group members to their alternatives. Pairs leading into a group are now banned and are discarded. Afterwards $F=P$ and $\Nk=Q$.
\item Give a full mark with label $\lab{upF}k$ to every $u\in A_k\setminus Q$ with $\widehat K_u(P)\ge\Kup$.
\end{enumerate}
If no move was returned, then for every pivot every move of one of its $\cS$ residents to an alternative outside the set $P$ at the time of selection has been tested and has failed: the alternative is either another member of the group, tested in (ii), or outside all groups, tested in (iii).

\begin{lemma}[Postconditions of Steps 4a and 4b]\label{lem:post4}
After Step~4a, every $(j,i)\in U_{\cB}$ with $i\notin\NH$ satisfies
\begin{equation}\label{eq:post4a}
  \trc{\cS}{i}+\trc{1}{i}+\tot{2}{i}+\tot{\cH}{i}+b_i+p_j>T .
\end{equation}
After Step~4b, every such pair satisfies
\begin{equation}\label{eq:post4b}
  d_i+\tot{\cH}{i}+b_i+p_j>T .
\end{equation}
\end{lemma}
\begin{proof}
Since $i\notin\NH$ at the end, $i$ was never in $Q$, so in the fresh pass the offer was attempted with all supports and rejected. Consider an $\cLk$ resident $a$ of $i$ that had no retained support in that attempt, and an alternative $u$ of $a$. Either $u\in Q$ at that time, or $u\in A_k$ and $\widehat K_u(P)\ge\Kup$. In the second case the inequality persists as $P$ grows, so $u$ is either in the final $Q$ or promoted in (iv). Thus $a$ is now trapped relative to $\Nk$. The other terms in~\eqref{eq:acc1} and~\eqref{eq:acc2} can only have grown. This argument uses only the fresh pass and is unaffected by restricted supports during replay.
\end{proof}

\subsection{Steps 5--7: high marks}

In Step~5 run the scan \lab{BH} on $U_{\cB}$. Let $V$ be the set of pairs in $U_{\cH}$ or among the passed pairs whose target is not in $\NH$.

In Step~6 run the scan \lab{HF} on $V$ and then a full batch on the passed pairs.

\begin{lemma}[Postcondition of Step 6]\label{lem:post6}
After Step~6, every $(j,i)\in V$ with $i\notin\NH$ satisfies
\begin{equation}\label{eq:post6}
  K_i+p_j>T .
\end{equation}
\end{lemma}
\begin{proof}
Every machine in the final set $\Gamma$ of the scan \lab{HF} is now in $F$. So $(j,i)$ was attempted and failed, and $K_i$ is at least the base used in that test.
\end{proof}

In Step~7 give every target of $V$ outside $\NH$ a high mark with label \lab{HH}. Then, in a separate substep, upgrade to a full mark with label \lab{richF} each of these machines that holds a huge job together with at least one other resident in $\cH\cup\cB$. Hence a machine that keeps the label \lab{HH} and holds a huge job has no other resident in $\cH\cup\cB$. We call this the \emph{old-\lab{HH} condition}; it remains true after later upgrades because the assignment is fixed during a build.

\subsection{Step 8: thresholds for ordinary big jobs}

Consider each $(j,i)\in U_{\cB}$ with $i\notin\NH$ separately. Start with the sum $d_i+\trc{\cH}{i}+p_j$ and add the ordinary big residents of $i$ in increasing rank until the sum exceeds $T$. This happens eventually, because the offer failed in the scan \lab{BH} and the final set $\Gamma$ of that scan is contained in $\NH$. The residents added form the \emph{prefix} of the offer, possibly empty, and the \emph{stopping rank} is the rank of its last element, or $0$ if it is empty. Ban the pair $(j,i)$ (a \emph{pair ban}). For each machine $i$ let $\rho_i$ be the largest stopping rank among its offers in this step. Ban at $i$ all arrivals of ordinary big jobs of rank at most $\rho_i$ (a \emph{rank ban}) and activate the ordinary big residents of $i$ of rank at most $\rho_i$.

The phase is now \emph{completed}. Every pair of $U$ is banned: light pairs by Steps~2 and~3, pairs in $U_{\cH}$ by Step~7 at the latest, and pairs in $U_{\cB}$ by a mark or by Step~8. The next phase begins.

\subsection{Witnesses}

\begin{lemma}\label{lem:witness}
Suppose the phase is completed.
\begin{enumerate}[label=(\alph*)]
\item Every acceptance in the scans \lab{BF}, \lab{BH} and \lab{HF} has a witness. The witness differs from the accepted target, is not accepted in the same scan, and is a witness only once in that scan.
\item Every \lab{BF} witness and every \lab{HF} witness receives a full mark in the following batch. For an \lab{HF} witness with witness job in class $\cLa$ the label is \lab{SF} or \lab{LF1}, and with witness job in class $\cS$ it is \lab{SF}.
\item Every \lab{BH} witness is unmarked when chosen and enters $\NH$ in Step~6 or~7 of the same phase, with one of the labels \lab{HF}, \lab{SF}, \lab{LF1}, \lab{LF2}, \lab{HH}, \lab{richF}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If no outgoing pair led outside $\Gamma$, all residents of $i$ in the classes sent on would be trapped relative to the sets used in the base. For \lab{BF} the base would then equal $v_i$, contradicting $v_i+p_j>T$. For \lab{BH} it would equal $d_i+\tot{\cH}{i}+b_i$, contradicting~\eqref{eq:post4b}. For \lab{HF} it would equal $v_i+e_i$, so the accepted offer would fit and the build would have ended. The remaining claims hold because the witness enters $\Gamma$ immediately.
(b) The witness pair is passed on and is unbanned, and the label follows the priority rule.
(c) The witness pair belongs to $V$.
\end{proof}

\section{Prices inside the marked region}\label{sec:prices}

This section and the next analyze the state at an arbitrary inspection. Prices and transfers serve only the analysis and have no influence on the search.

\subsection{Prices}

At an inspection a job is \emph{priced} if it is active, or if it is a resident in one of the classes $\cS,\cLa,\cLb,\cH$ that is trapped relative to the current banning set of its class. A priced job of size $p$ has price
\begin{equation}\label{eq:price}
w(p)=
\begin{cases}
p & 0<p\le\thb,\\
p-1 & \thb<p\le\cbar+1,\\
\cbar & \cbar+1<p\le\cbar+2,\\
\min(p,\Rh)-2 & \cbar+2<p\le 46,
\end{cases}
\end{equation}
and every other job has price $0$. On $(23,46]$ this is the function $w_{\cB}(p)=\max\{\min(p-1,\cbar),\ \min(p,\Rh)-2\}$, which is continuous, nondecreasing and $1$-Lipschitz; we extend it by $w_{\cB}(23)=22$. We have $0<w(p)\le p$ for all $p$. The \emph{discount} $p-w(p)$ is $0$ for light jobs, $1$ for $\cH$ jobs, in $[1,2]$ for ordinary big jobs, and at least $2$ for huge jobs. Write $z(C)$ for the total price of a set $C$ of jobs and $Z_i$ for the total price of the residents of $i$.

A configuration $C\in\cC_i(D)$ is \emph{exposed} at $i$ if $(j,i)\in U$ for some $j\in C$.

\begin{lemma}\label{lem:local}
Let $C$ be an unexposed configuration at $i$ and let $c\in\{\cS,\cLa,\cLb,\cH\}$ be a class whose banning set does not contain $i$. Then every priced job of class $c$ in $C$ is a resident of $i$ trapped relative to that banning set.
\end{lemma}
\begin{proof}
Let $j\in C$ be such a job. Jobs of these classes are activated only by a mark on their machine that bans their class. If $j$ is a resident of $i$, it is therefore inactive and priced only because it is trapped. If $j$ is not a resident of $i$ and is active, then $(j,i)\in U$ and $C$ is exposed. If $j$ is an inactive priced resident of another machine, all its alternatives, including $i$, lie in the banning set.
\end{proof}

\subsection{The bound for unexposed configurations}

For $i\in\NH$ define
\begin{equation}\label{eq:Y}
  Y_i=\begin{cases} 46 & i\in\Nb,\\ Y(d_i) & i\in\NH\setminus\Nb,\end{cases}
  \qquad Y(d)=\min\{46,\ \max(44,\ \cbar+d)\}.
\end{equation}

\begin{lemma}\label{lem:Y}
If $i\in\NH$ and $C$ is an unexposed configuration at $i$, then $z(C)\le Y_i$.
\end{lemma}
\begin{proof}
Always $z(C)\le p(C)\le 46$. Let $i\notin\Nb$; it suffices to show $z(C)\le\max(44,\cbar+d_i)$. Discard the unpriced jobs of $C$. By Lemma~\ref{lem:local} the remaining light jobs have total size $\vartheta\le d_i$. Let $b$ and $h$ be the numbers of $\cB$ and $\cH$ jobs in $C$. Since two big jobs, three $\cH$ jobs, or one big and two $\cH$ jobs exceed $46$, we have $(b,h)\in\{(0,0),(0,1),(0,2),(1,0),(1,1)\}$.
If $(b,h)$ is $(0,0)$ or $(0,1)$, then $z(C)\le 22+\vartheta<\cbar+d_i$.
If it is $(0,2)$ or $(1,1)$, the total discount is at least $2$ and $z(C)\le 44$.
If it is $(1,0)$ and $p$ is the size of the big job, then either $p\le\cbar+2$, whence $z(C)\le\cbar+\vartheta\le\cbar+d_i$, or the discount is at least $2$ and $z(C)\le 44$.
\end{proof}

\subsection{Lower bounds on the price of a set of residents}

Consider a set $R$ of residents of one machine. Its \emph{pattern} $(g,b,h)$ records the numbers of huge, ordinary big and $\cH$ jobs in $R$. Its \emph{virtual volume} counts a huge job as $46$, and its \emph{light volume} is the total size of its light jobs. In this subsection $z(R)$ denotes $\sum_{j\in R}w(p_j)$. The actual load of $R$ is at most $T\le 85$, and huge, ordinary big and $\cH$ jobs are larger than $38$, $23$ and $20$. Hence $g\le1$ and, unless $g=b=h=0$, we have $38g+23b+20h<85$. The $18$ possible patterns are
\[
  (0,0,h)_{h\le 4},\ (0,1,h)_{h\le 3},\ (0,2,0),\ (0,2,1),\ (0,3,0),\ (1,0,h)_{h\le 2},\ (1,1,0),\ (1,1,1),\ (1,2,0).
\]
We use four families of patterns: \emph{all}; \emph{non-huge} ($g=0$); \emph{old} ($g=0$ or $b=h=0$); and \emph{rich} ($g=1$ and $b+h\ge 1$).

Given a pattern, a volume $\kappa$ and a light volume $\ell\ge0$, consider the relaxation in which each ordinary big size ranges over $[23,\Rh]$, the combined size $\gamma$ of the $\cH$ and light jobs is any number $\gamma\ge\gamma_0:=\ell+h\thb$, and the virtual volume is at least $\kappa$. No upper bound on the volume is imposed. Every actual set $R$ of that pattern with virtual volume at least $\kappa$ and light volume at least $\ell$ is feasible for the relaxation, with objective value $z(R)=g\wh+\sum w_{\cB}(p_j)+\gamma-h$.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Use & Volume $\kappa$ & Light $\ell$ & Patterns & Floor $\Phi$ \\
\midrule
\lab{BF}, outside & $r$ & $0$ & non-huge & $36+\eps$ \\
\lab{B1} & $r$ & $\thS$ & non-huge & $37+\eps$ \\
\lab{B2} & $r$ & $\tha$ & non-huge & $38+\eps$ \\
\lab{BH}, $d=0$ & $r$ & $0$ & non-huge, $h\ge1$ & $37+\eps$ \\
\lab{BH}, $d=46-\cbar$ & $r$ & $46-\cbar$ & non-huge, $h\ge1$ & $39$ \\
\midrule
\lab{HH}, \lab{HF} & $61+\eps$ & $0$ & all & $51+3\he$ \\
\lab{HH}, $d=46-\cbar$ & $61+\eps$ & $46-\cbar$ & all & $56$ \\
\lab{richF} & $61+\eps$ & $0$ & rich & $55+\eps$ \\
\lab{HF} with $\cLb$ witness & $61+\eps$ & $\tha$ & all & $55+\eps$ \\
\lab{SF} & $73+\he$ & $0$ & all & $62+\eps$ \\
\lab{LF1}, \lab{WF1} & $65+\he$ & $0$ & all & $55+\eps$ \\
\lab{LF2}, \lab{WF2} & $64+\he$ & $0$ & all & $54+\eps$ \\
\midrule
old \lab{SF} & $73+\he$ & $0$ & old & $63+\eps$ \\
old \lab{LF1}, \lab{WF1} & $65+\he$ & $0$ & old & $55+\eps$ \\
old \lab{LF2}, \lab{WF2}, \lab{upF} & $64+\he$ & $0$ & old & $54+\eps$ \\
old pivot, extra job & $72+3\he$ & $0$ & old & $62+2\eps$ \\
\bottomrule
\end{tabular}
\caption{Lower bounds on $z(R)$. Here $61+\eps=T-23$, $73+\he=T-\thS$, $65+\he=T-\tha$, $64+\he=T-\thb=\Kup$ and $72+3\he=T-23+\thS$.}\label{tab:floors}
\end{table}

\begin{lemma}[Several big jobs]\label{lem:bigsum}
For $b\ge1$ and $23b\le\beta\le b\Rh$ let $\Psi_b(\beta)$ be the minimum of $\sum_{s=1}^b w_{\cB}(p_s)$ over $p\in[23,\Rh]^b$ with $\sum_s p_s=\beta$. Put $\alpha=\cbar+1-23$ and $\xi=\beta-23b$. Then
\[
  \Psi_b(\beta)=\beta-b-\max\bigl\{\min(m,\ \xi-m\alpha) : 0\le m\le b,\ \xi\ge m\alpha\bigr\}.
\]
Moreover $0\le\Psi_b(\beta+\delta)-\Psi_b(\beta)\le\delta$ whenever $\delta\ge0$ and $\beta+\delta\le b\Rh$.
\end{lemma}
\begin{proof}
With $x_s=p_s-23\in[0,\Rh-23]$, the discount of job $s$ is $1+\chi(x_s)$ where $\chi(x)=\min(1,\max(0,x-\alpha))$, and we maximize $\sum_s\chi(x_s)$ subject to $\sum_s x_s=\xi$. If exactly $m$ coordinates satisfy $x_s\ge\alpha$, the sum is at most $m$ and at most $\sum(x_s-\alpha)\le\xi-m\alpha$ over those coordinates. Conversely, for any admissible $m$, give $\alpha$ to $m$ coordinates and distribute the remaining $\xi-m\alpha$ by first adding up to $1$ to each of these $m$ coordinates and then filling any spare capacity. (Each coordinate has range $\Rh-23=15+\he\ge\alpha+1$.) This attains $\min(m,\xi-m\alpha)$. For the last claim, removing a total of $\delta$ from a minimizer for $\beta+\delta$, or adding $\delta$ to a minimizer for $\beta$, changes the objective by an amount in $[0,\delta]$ because $w_{\cB}$ is nondecreasing and $1$-Lipschitz.
\end{proof}

\begin{lemma}[Optimal split]\label{lem:split}
The minimum of the relaxation for the pattern $(g,b,h)$ is
\[
  \Phi_{g,b,h}(\kappa,\ell)=g\wh+\Psi_b(\beta^*)+\gamma^*-h,
\]
where $\Psi_0(0)=0$ and
\[
  \beta^*=\min\bigl\{b\Rh,\ \max(23b,\ \kappa-46g-\gamma_0)\bigr\},\qquad
  \gamma^*=\max\{\gamma_0,\ \kappa-46g-\beta^*\}.
\]
\end{lemma}
\begin{proof}
Take a feasible pair $(\beta,\gamma)$. Replacing $\gamma$ by $\max\{\gamma_0,\kappa-46g-\beta\}$ keeps feasibility and does not increase the objective. If now $\beta>\beta^*$, then $\beta>23b$ and $\beta>\kappa-46g-\gamma_0$, so $\gamma=\gamma_0$; lowering $\beta$ to $\beta^*$ is feasible and does not increase $\Psi_b$. If $\beta<\beta^*$, then $\beta<b\Rh$ and $\beta<\kappa-46g-\gamma_0$, so $\gamma=\kappa-46g-\beta$ and $\gamma-\gamma_0\ge\beta^*-\beta$. Shifting $\delta=\beta^*-\beta$ from $\gamma$ to $\beta$ leads to $(\beta^*,\gamma^*)$ and changes the objective by at most $\delta-\delta=0$, by Lemma~\ref{lem:bigsum}.
\end{proof}

Let $\Phi(\kappa,\ell)$ be the minimum of $\Phi_{g,b,h}(\kappa,\ell)$ over the patterns of a given family. Table~\ref{tab:floors} lists its values for all the cases we need.

\begin{lemma}\label{lem:floors}
For every row of Table~\ref{tab:floors} and every $0\le\eps\le1$, each set $R$ of residents of one machine with an admissible pattern, virtual volume at least $\kappa$ and light volume at least $\ell$ satisfies $z(R)\ge\Phi$. The same holds for the minimum of the relaxation.
\end{lemma}
\begin{proof}
We work in the relaxation. Since a huge job contributes a virtual discount of $46-\wh=10-\he$ and each ordinary big job a discount of at most $2$, every feasible point satisfies
\begin{equation}\label{eq:simple}
  z\ \ge\ \max\{\kappa,\ 46g+23b+h\thb+\ell\}-(10-\he)g-2b-h .
\end{equation}
In two places we use instead the exact value of Lemma~\ref{lem:split} for $b=1$, where $\Psi_1=w_{\cB}$.

\emph{Rows with $\kappa=r$.} Here $g=0$, and~\eqref{eq:simple} gives
\begin{align*}
(0,0,0):&\ z\ge r,\\
(0,0,1):&\ z\ge\max\{r,\ \ell+\thb\}-1,\\
(0,0,h),\ h\ge2:&\ z\ge\ell+h(\thb-1)\ge\ell+r,\\
(0,1,0):&\ z\ge\max\{r,\ 23+\ell\}-2,\\
b\ge1,\ b+h\ge2:&\ z\ge\ell+21b+(19+\he)h\ge\ell+40+\he\ge r.
\end{align*}
\begin{itemize}
\item \lab{BF}: all of these are at least $r-2$.
\item \lab{BH} with $\ell=0$: here $h\ge1$ and all are at least $r-1$.
\item \lab{BH} with $\ell=46-\cbar$: we get $\ell+\thb-1=39$ for $(0,0,1)$ and more elsewhere.
\item \lab{B1}: here $\ell=\thS$ and only $(0,1,0)$ needs a closer look. Lemma~\ref{lem:split} gives $\beta^*=r-\thS=\cbar+1$ and $\gamma^*=\thS$, so $\Phi_{0,1,0}=\cbar+\thS=r-1$. In words, a volume of $r$ that includes at least $\thS$ of light volume requires at most $r-\thS$ of big volume, whatever the actual size of the big resident.
\item \lab{B2}: here $\ell=\tha$, so $(0,0,1)$ gives $\max\{r,\ 39+\eps\}-1=r$ and $(0,1,0)$ gives at least $42+\he-2\ge r$.
\end{itemize}

\emph{Rows with $\kappa\ge61+\eps$, patterns with $g=0$.} The discount $2b+h$ is at most $6$, with equality only for $(0,3,0)$. In every such row except \lab{HH} with $d=46-\cbar$ we have $\kappa-6\ge\Phi$. In that row $\kappa-5\ge56$ and $(0,3,0)$ gives at least $63+\ell$.

\emph{Patterns with $g=1$.} For $(1,0,2)$, $(1,1,1)$ and $(1,2,0)$, \eqref{eq:simple} gives at least $74+\ell$. The other three give, by~\eqref{eq:simple},
\begin{align*}
(1,0,0):&\ \max\{\kappa-10+\he,\ \wh+\ell\},\\
(1,0,1):&\ \max\{\kappa-11+\he,\ 55+\eps+\ell\},\\
(1,1,0):&\ \max\{\kappa-12+\he,\ 57+\he+\ell\}.
\end{align*}
The first expression equals $\Phi$ in each row that admits $(1,0,0)$, except \lab{SF}, where it is $63+\eps$. The second is at least $55+\eps+\ell$, which covers all rows admitting $(1,0,1)$ other than \lab{SF}, and equals $62+\eps$ for \lab{SF}. The third is at least $57+\he$, which again covers all rows admitting $(1,1,0)$ other than \lab{SF}. For \lab{SF} and $(1,1,0)$, Lemma~\ref{lem:split} gives $\beta^*=T-\thS-46=\cbar+1$ and $\gamma^*=0$, hence $\wh+\cbar=62+\eps$.
\end{proof}

Each comparison $\kappa-6\ge\Phi$ and each identity used above is between affine functions of $\eps$ and can be checked at $\eps=0$ and $\eps=1$. Only the lower bounds are needed below.

\begin{lemma}[Dependence on the trapped load]\label{lem:lip}
Fix $\kappa$ and a family of patterns and let $f(d)=\Phi(\kappa,d)$ for $d\ge0$. Then
\[
  \inf_{d\ge0}\bigl(f(d)-Y(d)\bigr)=\min\{f(0)-44,\ f(46-\cbar)-46\}.
\]
\end{lemma}
\begin{proof}
The function $f$ is nondecreasing, and $f(d+\delta)\le f(d)+\delta$ because adding $\delta$ to $\gamma$ turns any feasible point for $d$ into one for $d+\delta$. Let $d_0=44-\cbar<d_1=46-\cbar$. For $d\le d_0$, $f(d)-Y(d)\ge f(0)-44$. For $d\ge d_1$, $f(d)-Y(d)\ge f(d_1)-46$. For $d_0\le d\le d_1$, $f(d)-(\cbar+d)\ge f(d_1)-(d_1-d)-(\cbar+d)=f(d_1)-46$.
\end{proof}

\subsection{Transfers}

In every completed phase the bookkeeping transfers of Table~\ref{tab:transfers} are made. They remain in force for the rest of the build, also after either endpoint is upgraded. Let $\Delta_i$ be the total received by $i$ minus the total paid by $i$.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Transfer & Amount & Step & Payer & Payee \\
\midrule
$\tBF$ & $10-\he$ & 2 & witness of the \lab{BF} acceptance & accepted \lab{BF} target \\
$\tBa$ & $9-\he$ & 4a & pivot of the group & selected target $X$ \\
$\tBb$ & $8-\he$ & 4b & pivot of the group & selected target $X$ \\
$\sS$ & $10-\he$ & 4a, 4b & small partner of the pivot & pivot in $A_k$ \\
$\tH$ & $7+\he$ & 5 & witness of the \lab{BH} acceptance & accepted \lab{BH} target \\
$\tHF$ & $2-\he$ & 6 & witness of the \lab{HF} acceptance, & accepted \lab{HF} target \\
 & & & if the witness job is in $\cS$ or $\cLa$ & \\
 & $0$ & 6 & witness, if the witness job is in $\cLb$ & accepted \lab{HF} target \\
\bottomrule
\end{tabular}
\caption{Transfers. The pivot is the first member of the group $W$ in the fixed machine order. The transfer $\sS$ is made exactly when the pivot lies in $A_k$ and has a small partner.}\label{tab:transfers}
\end{table}

\begin{lemma}[Structure of debts and credits]\label{lem:ledger}
Consider any machine $i$ during a build.
\begin{enumerate}[label=(\alph*)]
\item Both endpoints of every transfer lie in $\NH$ at the end of the phase in which it is made. Hence $\sum_{i\in\NH}\Delta_i=0$.
\item The machine $i$ pays $\tH$ at most once. It does so only if it was unmarked on entering Step~5 of some phase and entered $\NH$ in Step~6 or~7 of that phase.
\item The machine $i$ pays at most one of the transfers $\tBF,\tBa,\tBb,\sS,\tHF$, and only in the step in which it enters $F$.
\item The machine $i$ receives at most one transfer. The transfers $\tBF,\tBa,\tBb,\tH$ are received only by a machine that enters $\NH$ directly from the unmarked state in Steps~2--5; such a machine never pays $\tH$.
\item If $i$ pays $\tH$ together with one of $\tBF,\tBa,\tBb,\sS$, then $i$ carried the label \lab{HH} before entering $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) follows from Lemma~\ref{lem:witness} and the execution of Step~4: selected targets, group members and small partners are all marked within the step.
(b) By Lemma~\ref{lem:witness}(c) a \lab{BH} witness is unmarked before Step~5 and marked afterwards, and a machine leaves the unmarked state once.
(c) Each of these payers enters $F$ in the same step: witnesses by Lemma~\ref{lem:witness}(b), pivots and internal small partners in substep~(ii), external small partners in substep~(iii). A machine enters $F$ once. Within Step~2 or Step~6 it is a witness at most once. Within one execution of Step~4 the groups are disjoint, the small partners are distinct, and no pivot is a small partner.
(d) The payees of $\tBF,\tBa,\tBb,\tH,\tHF$ are unmarked targets accepted in a scan, and $\sS$ is received only by an old \lab{HH} machine on entering $F$. A machine accepted in Steps~2--5 is in $\NH$ before the scan \lab{BH} chooses further witnesses, or is itself a \lab{BH} target, which cannot be a \lab{BH} witness.
(e) These four transfers are paid in Steps~2--4. A debt $\tH$ of the payer must stem from an earlier phase, and the only way to incur $\tH$ without entering $F$ in the same phase is to keep the label \lab{HH}.
\end{proof}

\subsection{The balance on marked machines}

\begin{proposition}\label{prop:balance}
At every inspection, $Z_i+\Delta_i\ge Y_i+\he$ for all $i\in\NH$. Consequently
\begin{equation}\label{eq:balance}
  \sum_{i\in\NH}(Z_i-Y_i)\ \ge\ \he\,|\NH| .
\end{equation}
\end{proposition}

For each machine we exhibit a set $R$ of priced residents to which a row of Table~\ref{tab:floors} applies, so that $Z_i\ge z(R)$. Residents that were trapped or active when $i$ was marked remain priced. When a failed test $x+p_j>T$ is used with an upper bound $\bar p\ge p_j$, the volume $x$ exceeds $T-\bar p$. Table~\ref{tab:balance} collects the outcome. We say that $i$ is \emph{indebted} if it pays $\tH$.

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Current role & Floor & Possible debts & Worst balance & Needed \\
\midrule
\lab{BF} & $36+\eps$ & --- & $46+\he$ & $46+\he$ \\
\lab{B1} & $37+\eps$ & --- & $46+\he$ & $46+\he$ \\
\lab{B2} & $38+\eps$ & --- & $46+\he$ & $46+\he$ \\
\lab{BH}, $d=0$ & $37+\eps$ & --- & $44+3\he$ & $44+\he$ \\
\lab{BH}, $d=46-\cbar$ & $39$ & --- & $46+\he$ & $46+\he$ \\
\lab{HH}, $d=0$ & $51+3\he$ & $\tH$ & $44+\eps$ & $44+\he$ \\
\lab{HH}, $d=46-\cbar$ & $56$ & $\tH$ & $49-\he$ & $46+\he$ \\
\lab{richF} & $55+\eps$ & $\tH$ & $48+\he$ & $46+\he$ \\
\lab{HF}, $\cS$ or $\cLa$ witness & $51+3\he$ & $\tH$ & $46+\he$ & $46+\he$ \\
\lab{HF}, $\cLb$ witness & $55+\eps$ & $\tH$ & $48+\he$ & $46+\he$ \\
\midrule
\multicolumn{5}{@{}l}{\emph{Full marks on machines that never carried \lab{HH}}}\\
\lab{SF} & $62+\eps$ & $\tBF$; $\sS$; $\tH+\tHF$ & $52+3\he$ & $46+\he$ \\
\lab{LF1}, \lab{WF1} & $55+\eps$ & $\tBa$ & $46+3\he$ & $46+\he$ \\
 & & $\tH+\tHF$ & $46+\eps$ & \\
\lab{LF2}, \lab{WF2} & $54+\eps$ & $\tBb$ & $46+3\he$ & $46+\he$ \\
 & & $\tH$ & $47+\he$ & \\
\midrule
\multicolumn{5}{@{}l}{\emph{Full marks on former \lab{HH} machines}}\\
\lab{SF} & $63+\eps$ & $\tH+\tBF$; $\tH+\sS$; $\tH+\tHF$ & $46+\eps$ & $46+\he$ \\
\lab{LF1}, \lab{WF1} non-pivot & $55+\eps$ & $\tH+\tHF$ & $46+\eps$ & $46+\he$ \\
\lab{LF2}, \lab{WF2} non-pivot, \lab{upF} & $54+\eps$ & $\tH$ & $47+\he$ & $46+\he$ \\
pivot with partner & $55+\eps$; $54+\eps$ & $\tH+\tBk$ & $49+\he$ & $46+\he$ \\
pivot without partner & $62+2\eps$ & $\tH+\tBk$ & $46+2\eps$ & $46+\he$ \\
\bottomrule
\end{tabular}
\caption{Balance $z(R)+\Delta_i$ in the worst case for each role. Alternatives separated by semicolons exclude each other, and any listed debt may be absent. Credits retained from an earlier \lab{B1}, \lab{B2} or \lab{BH} mark are ignored.}\label{tab:balance}
\end{table}

\paragraph{Which roles occur.}
An unmarked machine can enter $\NH$ as \lab{BF}, \lab{B1}, \lab{B2}, \lab{BH}, \lab{HF}, \lab{HH} (possibly upgraded at once to \lab{richF}), or through a full batch or a group. The only later changes are upgrades to $F$: from \lab{B1} by an $\cS$ arrival; from \lab{B2} by an $\cS$ or $\cLa$ arrival; from \lab{BH} or \lab{HH} by any light arrival; and from \lab{HH} also by promotion. Here an arrival of a class means a full batch with the label of that class or, for $\cLa$ and $\cLb$, membership in a group of that level. We treat these cases in turn. In each case omitting a debt or adding an ignored credit only increases the balance.

\paragraph{Machines marked for a big request.}
Let $i$ carry \lab{BF}, \lab{B1} or \lab{B2}, and let $(j,i)$ be the accepted offer. Then $\Delta_i$ is the corresponding credit.
For \lab{BF} let $R$ be all non-huge residents; $p(R)=v_i>T-p_j\ge r$.
For \lab{B1} let $R$ consist of the $\cS$ residents trapped relative to $F$ and all residents in $\cLa,\cLb,\cH$ and all ordinary big residents. By~\eqref{eq:post2}, $p(R)>r$, and $R$ contains an $\cLa$ job because the group was nonempty, so its light volume exceeds $\thS$.
For \lab{B2} take the trapped $\cS$ and $\cLa$ residents together with all residents in $\cLb,\cH$ and all ordinary big residents; by~\eqref{eq:post4a}, $p(R)>r$, and the light volume exceeds $\tha$.
In all three cases $z(R)+\Delta_i\ge46+\he$.

\paragraph{High marks.}
Let $i$ carry \lab{BH}. Take for $R$ the currently trapped light residents, all $\cH$ residents and all ordinary big residents. Then $p(R)>r$ by~\eqref{eq:post4b}, $R$ has an $\cH$ job (the witness job), its light volume is $d_i$, and $\Delta_i=\tH$. With $f(d)=\Phi(r,d)$ over non-huge patterns with $h\ge1$, Lemma~\ref{lem:lip} and Table~\ref{tab:floors} give
\[
  Z_i+\Delta_i-Y_i\ge\min\{37+\eps-44,\ 39-46\}+7+\he=\he.
\]

Let $i$ carry \lab{HH}. Take the residents counted in the current core $K_i$. By~\eqref{eq:post6} and $p_j\le23$ their virtual volume exceeds $T-23$, and their light volume is $d_i$. Now $\Delta_i\ge-\tH$, and with $f(d)=\Phi(T-23,d)$ over all patterns,
\[
  Z_i+\Delta_i-Y_i\ge\min\{51+3\he-44,\ 56-46\}-7-\he=\eps.
\]

\paragraph{Machines fully marked for an $\cH$ offer.}
For the labels \lab{richF} and \lab{HF} let $R$ be all residents of $i$; the virtual load exceeds $T-23$. For \lab{richF} this follows from~\eqref{eq:post6}. A \lab{richF} machine has a rich pattern and $\Delta_i\ge-\tH$, so the balance is at least $48+\he$. For \lab{HF} the accepted offer did not fit, since otherwise the build would have ended, and a witness exists. If the witness job is in $\cS$ or $\cLa$, then $\Delta_i\ge\tHF-\tH$ and the balance is at least $51+3\he+2-\he-7-\he=46+\he$. If it is in $\cLb$, the light volume of $R$ exceeds $\tha$ and the balance is at least $55+\eps-7-\he=48+\he$ without any credit.

\paragraph{Light arrivals at machines that never carried \lab{HH}.}
Let $i$ be in $F$ with a label \lab{SF}, \lab{LF1}, \lab{LF2}, \lab{WF1} or \lab{WF2}, and suppose $i$ never carried \lab{HH}. Let $R$ be all residents. Some light offer to $i$ failed to fit. We assign $i$ to the row \lab{SF} if $i$ has label \lab{SF} or pays $\sS$ as an internal small partner, in which case an $\cS$ offer failed and the virtual load exceeds $T-\thS$; otherwise to the row of the class $\cLk$ indicated by its label, where an offer of that class failed and the virtual load exceeds $T-\thk$. By Lemma~\ref{lem:ledger} the possible debts are as follows.
\begin{itemize}
\item Row \lab{SF}: at most one of $\tBF$, $\sS$, $\tHF$, and $\tH$ only alone or with $\tHF$. The total paid is at most $\max\{10-\he,\ 9\}=10-\he$, leaving $62+\eps-10+\he=52+3\he$.
\item Row $\cLa$: either $\tBa$ as a pivot, leaving $55+\eps-9+\he=46+3\he$, or $\tH$ and $\tHF$, leaving $55+\eps-9=46+\eps$. The debts $\tBF$ and $\sS$ require a failed $\cS$ offer.
\item Row $\cLb$: either $\tBb$ as a pivot, leaving $54+\eps-8+\he=46+3\he$, or $\tH$, leaving $47+\he$. An \lab{HF} witness in this row has an $\cLb$ witness job by Lemma~\ref{lem:witness}(b) and pays nothing for it.
\end{itemize}
A machine upgraded from \lab{B1}, \lab{B2} or \lab{BH} falls under this paragraph. It keeps its credit, is not indebted, and can incur only the debts compatible with the classes still admitted, so it is covered.

\paragraph{Light arrivals at former \lab{HH} machines.}
Now let $i$ be a machine that carried \lab{HH} and was later upgraded to $F$. All its residents, and every subset of them, satisfy the old-\lab{HH} condition, and $i$ may be indebted. Unless $i$ is a pivot, use all residents and the same assignment to rows as above.
In row \lab{SF}, $i$ pays $\tH$ and at most one of $\tBF,\sS,\tHF$, leaving at least $63+\eps-17=46+\eps$.
In row $\cLa$, $i$ pays at most $\tH+\tHF=9$, leaving $46+\eps$.
In row $\cLb$, which also covers \lab{upF1} and \lab{upF2} because there $K_i\ge\Kup=T-\thb$ at the time of promotion, $i$ pays at most $\tH$, leaving $47+\he$.

\paragraph{Selected old-\lab{HH} pivots.}
Let $\pi\in A_k$ be the pivot selected for a group in Step~4a or~4b, and let $P$ denote the temporary set just before that selection, so that $\widehat K_\pi(P)<\Kup$ by~\eqref{eq:support}. The pivot pays $\tBk$ and possibly $\tH$.

If $\pi$ has a small partner, it receives $\sS$. Using all residents and the failed $\cLk$ offer, the balance is at least $55+\eps+1-7-\he$ for $k=1$ and $54+\eps+2-7-\he$ for $k=2$, that is, $49+\he$.

Otherwise every $\cS$ resident of $\pi$ is trapped relative to $P$. The virtual load of $\pi$ exceeds $T-\thk\ge\Kup>\widehat K_\pi(P)$. The only residents missing from $\widehat K_\pi(P)$ are $\cLa$ residents not trapped relative to $\hNa$ and $\cLb$ residents not trapped relative to $\hNb$, so such a resident $a$ exists. Let $R_0$ be the set of residents counted in $K_\pi$ when $\pi$ received the label \lab{HH}. Its virtual volume exceeds $T-23$ by~\eqref{eq:post6}, and $a\notin R_0$ because the sets $\Na,\Nb$ at that time were contained in $\hNa,\hNb$. Thus $R=R_0\cup\{a\}$ has virtual volume above $T-23+\thS$. The balance is at least $62+2\eps-(7+\he)-(9-\he)=46+2\eps$.

This exhausts all reachable combinations of role, debts and credits. Summing over $i\in\NH$ and applying Lemma~\ref{lem:ledger}(a) proves~\eqref{eq:balance}.

\begin{remark}[Choice of constants]\label{rem:tight}
Several rows of Table~\ref{tab:balance} are tight at $\eps=0$. The following calculation, in units with $D=1$ and $T=1+R$, indicates why the present scheme stops at $R=19/23$. Keep the structure of the scheme and let the discount $\delta$ of an $\cH$ job and the cutoff $\theta$ of $\cS$ vary: huge jobs have price $R-2\delta$, $Y(0)=1-2\delta$, $\tH=1-R-\delta$, $\tBF=1-R+2\delta$ and $\tBa=1-R+\delta$. Evaluated on machines that hold one huge job and otherwise light load, the estimates used above for an indebted \lab{HH} machine, an indebted former \lab{HH} machine paying $\tBF$, and an indebted pivot without partner become
\[
  3R-\tfrac52+\delta\ge0,\qquad 4R-\theta-3-3\delta\ge0,\qquad 4R+\theta-\tfrac72-2\delta\ge0 .
\]
Adding these with weights $5,1,1$ gives $23R-19\ge0$, with equality for our choice $R=19/23$, $\delta=1/46$, $\theta=11/46$. This observation concerns only the three estimates within this particular parametrization.
\end{remark}

\section{Unmarked machines and the length of a build}\label{sec:mass}

Let $x$ be a feasible solution of~\eqref{eq:clp}. Number the inspections of a build by $t=0,1,2,\dots$. Let $\mu_t$ be the total mass $x_{iC}$ of the pairs $(i,C)$ for which $C$ is exposed at $i$ in inspection $t$, and let $\Sigma_t=\sum_{t'<t}\mu_{t'}$. These quantities are used only in the analysis.

\subsection{Exposures}

\begin{lemma}[At most three exposures]\label{lem:three}
Fix a pair $(i,C)$. During one build, $C$ is exposed at $i$ in at most three inspections. While $i$ is unmarked, $C$ has been exposed at $i$ at most once, and then only through its unique big job $j$, for which a pair ban $(j,i)$ was imposed in Step~8.
\end{lemma}
\begin{proof}
A configuration contains at most one big job. Consider an inspection in which $C$ is exposed at $i$ and the phase that follows.
\begin{itemize}
\item If some light job of $C$ exposes it, that request lies in $U_{\cS}$, $U_1$ or $U_2$, and $i$ is in $F$ after Step~3. No later exposure at $i$ is possible.
\item Otherwise, if some $\cH$ job of $C$ exposes it, then $i$ is in $\NH$ after Step~7, so later exposures can come only from light jobs.
\item Otherwise only the big job $j\in C$ exposes it. The pair $(j,i)$ is banned by the end of the phase, either because $i$ entered $\NH$ or by a pair ban in Step~8.
\end{itemize}
Hence the exposures of $(i,C)$ occur in the order: at most one through the big job alone, at most one through $\cH$ jobs (and no light job), at most one involving a light job. Although there are four levels of marks, a direct $\cLa$ or $\cLb$ request closes its target completely, so the intermediate levels add no exposures. If $i$ is still unmarked, every earlier exposure was of the first kind and was settled in Step~8.
\end{proof}

In particular $\Sigma_t+\mu_t\le3|M|$, and the part of $\Sigma_t$ coming from any single machine is at most $3$. The bound of three is attained in one of the test instances of Section~\ref{sec:verif}.

\subsection{Unmarked machines}

\begin{lemma}[Outside lemma]\label{lem:outside}
Let $i\notin\NH$ and let $C$ be an unexposed configuration at $i$. Then $z(C)\le Z_i$. If $C$ was exposed at $i$ in an earlier inspection, then $z(C)\le Z_i-\he$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:local}, every priced job of $C$ outside class $\cB$ is a resident of $i$. If $C$ has no priced big job, or its big job resides on $i$, then $z(C)\le Z_i$. So let $j\in C$ be a priced big job not residing on $i$; it may be the root. Since $j$ is active and $C$ is unexposed, $(j,i)$ is banned. No big resident of $i$ lies in $C$. We show that in each case some priced residents of $i$ outside $C$ pay for $w(p_j)$.

\emph{Leap ban.} The huge resident $g$ of $i$ is active and $w(p_g)=\wh\ge w(p_j)$.

\emph{Rank ban.} Then $j$ is an ordinary big job whose rank is at most the stopping rank $\rho$ of some offer, and the resident of $i$ with rank $\rho$ is active. Its price is at least $w(p_j)$ because $w_{\cB}$ is nondecreasing.

\emph{Pair ban.} Let $R$ consist of the residents counted in $d_i+\trc{\cH}{i}$ when the ban was imposed, together with the prefix of that offer. All of $R$ is priced now, $R$ contains no huge job, and $p(R)+p_j>T$. As $p(R\cap C)\le46-p_j$, we get $p(R\setminus C)>r$. The first row of Table~\ref{tab:floors} yields $z(R\setminus C)\ge36+\eps=\wh+\he\ge w(p_j)+\he$.

In each case, writing $R'$ for the paying residents, $Z_i-z(C)\ge z(R'\setminus C)-w(p_j)\ge0$. If $C$ was exposed earlier, Lemma~\ref{lem:three} provides a pair ban for its big job $j$, which is still active, and the third case applies whether or not another ban is also present.
\end{proof}

\subsection{Growth of the exposed mass}

\begin{lemma}\label{lem:q0}
$\mu_0\ge1$.
\end{lemma}
\begin{proof}
Before inspection $0$ there are no marks. If the root is not big, every configuration containing it is exposed. If the root is big and Step~1 found $q$ leap destinations, then $q+1$ big jobs are active. Configurations containing them have total mass at least $q+1$, since no configuration contains two. At most $q$ of this mass lies on leap destinations, and all the rest is exposed.
\end{proof}

\begin{lemma}[Mass inequality]\label{lem:mass}
For every inspection $t$,
\begin{equation}\label{eq:mass}
  w(p_{\mathrm{root}})+\frac{\eps}{6}\,\Sigma_t\ \le\ 47\,\mu_t .
\end{equation}
\end{lemma}
\begin{proof}
Write $\mu_t(i)$ and $\Sigma_t(i)$ for the contributions of machine $i$, and $\mathrm{val}_i=\sum_C x_{iC}z(C)$. Every priced job is covered with mass at least $1$ and, except for the root, resides on some machine, so $\sum_i\mathrm{val}_i\ge\sum_i Z_i+w(p_{\mathrm{root}})$.

For $i\in\NH$, Lemma~\ref{lem:Y}, $Y_i\ge0$ and $z(C)\le46$ give $\mathrm{val}_i\le Y_i+46\mu_t(i)$. Summing and using~\eqref{eq:balance} and $\Sigma_t(i)\le3$,
\[
  \sum_{i\in\NH}\mathrm{val}_i\le\sum_{i\in\NH}\Bigl(Z_i-\frac{\eps}{6}\Sigma_t(i)+47\mu_t(i)\Bigr).
\]
For $i\notin\NH$ let $n_C\in\{0,1\}$ indicate whether $C$ was exposed at $i$ earlier. If $C$ is unexposed now, $z(C)+\tfrac{\eps}{6}n_C\le Z_i$ by Lemma~\ref{lem:outside}. If it is exposed now, $z(C)+\tfrac{\eps}{6}n_C\le47$. As the mass at $i$ is at most $1$ and $Z_i\ge0$,
\[
  \mathrm{val}_i+\frac{\eps}{6}\Sigma_t(i)\le Z_i+47\mu_t(i).
\]
Adding these inequalities over all machines gives~\eqref{eq:mass}.
\end{proof}

\begin{proposition}\label{prop:depth}
Suppose~\eqref{eq:clp} is feasible for $D$. Then every frontier is nonempty and every build returns a move within $|M||J|+1$ phases. If $\eps>0$, it does so within
\begin{equation}\label{eq:cap}
  \Lambda=\min\Bigl\{|M||J|+1,\ \ 2+\ceil{\frac{282}{\eps}}\ceil{\log_2(3|M|+1)}\Bigr\}
\end{equation}
phases.
\end{proposition}
\begin{proof}
Since $w(p_{\mathrm{root}})>0$, \eqref{eq:mass} gives $\mu_t>0$, so $U\neq\emptyset$. Each completed phase bans at least one previously unbanned pair, hence at most $|M||J|$ phases are completed and a move is returned in one of the first $|M||J|+1$ phases. This holds also for $\eps=0$.

Now let $\eps>0$, $a=\eps/282$, $\nu=\ceil{282/\eps}$ and $\ell=\ceil{\log_2(3|M|+1)}$. By Lemma~\ref{lem:q0}, $\Sigma_1\ge1$. Whenever inspection $t\ge1$ takes place, \eqref{eq:mass} gives $\Sigma_t+\mu_t\ge(1+a)\Sigma_t$, and by induction $\Sigma_t+\mu_t\ge(1+a)^t$. Thus the accumulated mass at least doubles every $\nu$ phases, as $(1+a)^\nu\ge1+\nu a\ge2$; for $\eps=1/100$ this means $\nu=28200$ phases per doubling. Inspection $t=\nu\ell$ cannot take place, because $(1+a)^{\nu\ell}\ge2^\ell>3|M|\ge\Sigma_t+\mu_t$. Hence a move is returned no later than in phase $\nu\ell$, that is, within the first $\nu\ell+1$ phases, and the cap~\eqref{eq:cap} is sufficient. The bound does not depend on the smallest job size.
\end{proof}

\section{Progress across builds}\label{sec:replay}

We now show that the builds of one insertion cannot cycle. The argument of this section does not use feasibility of the LP.

\subsection{Signatures}

Each build records a sequence of integer tuples, one for every substep it executes, in the following order. A completed phase contributes $19$ entries with $37$ coordinates in total.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Substeps (in execution order) & Entry & Count \\
\midrule
Step 1 without a path & $(\text{total number of leap destinations})$ & 1 \\
\lab{BF} scan; batch; $U_1$ batch; $U_2$ batch & $(|\mathcal T|,\ -N(\mathcal T))$ & 4 \\
for $k=1,2$: substep (i) & $(|\mathcal T|,\ -N(\mathcal T))$ & 2 \\
\phantom{for $k=1,2$:} substep (ii) & $(-N(\text{pivots}),\ -N(\text{other members}))$ & 2 \\
\phantom{for $k=1,2$:} substeps (iii), (iv) & $(|\mathcal T|,\ -N(\mathcal T))$ & 4 \\
\lab{BH} scan; \lab{HF} scan; batch; \lab{HH}; \lab{richF} & $(|\mathcal T|,\ -N(\mathcal T))$ & 5 \\
Step 8 & $(\sum_i\rho_i,\ -N_8)$ & 1 \\
\bottomrule
\end{tabular}
\end{center}
Here $\mathcal T$ is the set of machines marked in the substep and $N(\cdot)$ is the number of their \emph{relevant} residents, namely all residents in the classes banned by the mark given in that substep. For every full mark, including both kinds of promotion, all residents are relevant. In Step~8 the maximum $\rho_i$ is taken over the offers of the current step only, independently of earlier rank bans, and $N_8$ is the number of ordinary big residents of these machines $i$ with rank at most $\rho_i$.

An entry is recorded for every executed substep, \emph{including substeps in which nothing happens}; for instance an empty batch records $(0,0)$. This keeps corresponding substeps of consecutive builds aligned. A substep that returns a move records its entry before returning. A successful Step~1 records no entry. The \emph{signature} of the build is the sequence of entries followed by the terminal entry $(|M||J|+1)$. This entry is larger than any other, since the first coordinate of every other entry is at most $|M||J|$. Signatures are compared lexicographically.

\begin{proposition}\label{prop:progress}
If a build returns a move that does not place the root, the signature of the next build is strictly larger.
\end{proposition}

\subsection{Setting of the comparison}

Call the two builds \emph{old} and \emph{new}. Let $j_*$ be the job moved by the old build or, for a path, its first job $j_0$. By the discussion of Step~1, $j_*$ was first activated in some substep of Steps~2--8; let $\sigma$ be the index of that substep's entry. All other jobs moved along a path are huge jobs activated in the final Step~1 of the old build, after $\sigma$. The departure of $j_*$ takes place after substep $\sigma$, except in two cases where it takes place in substep $\sigma$ itself: an $\cLk$ job moving from $X$ to a support in substep~(i), and an $\cS$ job moving from a pivot to another member of its group in substep~(ii).

We compare the builds entry by entry up to index $\sigma$. We maintain the following invariant: if the first $s$ entries agree, where $s\le\sigma$, then after these $s$ substeps the two builds agree in the four mark sets, all labels, all bans, the set of active jobs and their positions, and the accepted offers and groups. Consequently the frontiers and all sets of offers derived from them agree. The choice of witnesses and small partners plays no role. For each substep $s\le\sigma$ reached with equal prefixes we show that the new entry is at least the old one, that equality extends the invariant, and that for $s=\sigma$ the new entry is strictly larger.

Two elementary observations are used throughout. Consider a substep $s\le\sigma$ and the state before it.

\begin{enumerate}[label=(O\arabic*)]
\item\label{obs:loss} Let $i$ be a machine and $c$ a class banned at $i$ before substep $s$, or banned at $i$ by substep $s$ in the old build. Then the set of residents of $i$ in class $c$ in the new build is contained in the corresponding set in the old build. Indeed no move executed after such a ban enters $i$ with a job of class $c$. The only exceptions are the two same-substep moves just mentioned, which we handle separately.
\item\label{obs:trap} Let $c\in\{\cS,\cLa,\cLb,\cH\}$, let $G_0$ be the banning set of $c$ at some moment up to the start of substep $s$, let $G\subseteq G_0$, and let $i\notin G_0$. Then the residents of $i$ in class $c$ trapped relative to $G$ are the same in both builds. Indeed the only job outside class $\cB$ whose position differs is $j_*$. Its origin is outside $G_0$, because $j_*$ is activated only in substep $\sigma\ge s$, and its destination is outside $G_0$, because moves respect the bans in force. So $j_*$ is trapped relative to $G$ at neither endpoint.
\end{enumerate}
If the old move was a path, only big jobs changed their positions. Every big job that arrives does so at a machine where its arrival was permitted in the final step of the old build; such a machine is unmarked throughout the comparison. Apart from $j_*$, every arriving job is huge.

\subsection{Paths}

Consider an unsuccessful Step~1 of the old build before $\sigma$. The initially active big jobs agree. Every leap destination $i$ found in this step in the old build still holds the same huge job, since that job was activated before $\sigma$ and cannot be moved later. Every arc $(j,i)$ into $i$ that was feasible in the old build is feasible in the new one: losing a resident lowers $v_i$; if a job outside class $\cB$ arrived at $i$, then afterwards $v_i\le T-46\le T-p_j$; and no big job arrived at $i$ later. Therefore, if the new search finds no path, it reaches all old leap destinations. Equal counts then imply equal sets of leap destinations and of activated huge jobs. The predecessor arcs may differ, which is immaterial. If the new search finds a path, its terminal entry exceeds the old entry.

\subsection{Ordinary scans, batches and promotions}

\paragraph{Scans \lab{BF}, \lab{BH}, \lab{HF}.}
On a target accepted in the old scan, the relevant residents can only have been lost, by~\ref{obs:loss}. For \lab{BH} the term $d_i$ is unchanged by~\ref{obs:trap}. The new scan replays the old acceptances first. Inductively along this list, each old acceptance is repeated and the temporary set $\Gamma$ is contained in the old one: the target is neither marked nor in $\Gamma$, its outgoing pairs form a subset of the old ones, and each term of its base is at most the old value. So the number of acceptances does not decrease. If it is equal, the accepted offers coincide and the number of relevant residents does not increase; if that is equal too, these residents and the passed pairs coincide. If the new build returns a move in a substep $s<\sigma$ whose entries agree, here or in any other kind of substep, its next entry is the terminal one and gives the increase.

\paragraph{Batches.}
In a full batch and in the \lab{HH} substep the set of targets is determined by earlier data and is the same in both builds. By~\ref{obs:loss} relevant residents can only be lost, and equal counts give equal sets. The \lab{richF} substep depends only on the $\cH$ and $\cB$ residents just activated, so it is identical.

\paragraph{Promotion.}
In substep~(iv) of Step~4, once the preceding entries agree, so do $A_k$, $P$, $Q$, $\hNa$ and $\hNb$, and $P$ equals $F$ at the start of the substep. A candidate $u\in A_k\setminus Q$ is an old \lab{HH} machine outside $P$, $\hNa$ and $\hNb$. Its residents in $\cH\cup\cB$ were activated before $\sigma$ and have not moved, and its trapped light residents are unchanged by~\ref{obs:trap}. Hence the same machines are promoted. Any light resident leaving a promoted machine is counted in $N(\mathcal T)$.

\subsection{Group scans}

Consider the group scan of level $k$ when its substep~(i) has index $s\le\sigma$. After the groups have been selected, the only moves that can enter an old group are the following, and each affects a single group.
\begin{enumerate}[label=(E\arabic*)]
\item\label{ex:1} In substep~(i), an $\cLk$ job moves from a selected $X$ to one of its supports $u\in W$. Since $X\notin\hNk$, this job contributes nothing to $\widehat K_u(P)$, and it does not affect small neighborhoods.
\item\label{ex:2} In substep~(ii), an $\cS$ job moves from a pivot to another member $u$ of the same group. The pivot was outside $P$ before the group was selected, so the job contributes nothing to $\tr{\cS}{u}{P'}$ for any subset $P'$ of that set. The union of $W$ with the small neighborhood of the group is unchanged, as it is determined by $W$ and the eligibility sets of the $\cS$ jobs residing in $W$.
\end{enumerate}
All later moves obey the full marks on $W$. Thus, apart from~\ref{ex:1} and~\ref{ex:2}, the residents of old group members can only decrease. On an old selected target $X$ the residents in the classes banned at level $k$ can only decrease by~\ref{obs:loss}, and the terms $\tr{\cS}{X}{\hF}$ and, for $k=2$, $\tr{1}{X}{\hNa}$ are unchanged by~\ref{obs:trap}. The sets $A_k$ and the frozen sets agree in both builds.

\paragraph{Replay of the acceptances.}
We claim by induction along the stored list that every old acceptance $(j,X,W)$ is repeated with a group $W'\subseteq W$, and that before each attempt the new sets $P',Q'$ are contained in the old sets $P,Q$. The target $X$ is available since $X\notin Q'$. Take a remaining $\cLk$ resident of $X$ and one of its old supports $u$. Then $u\notin Q'$. If $u\in A_k$, we have $\widehat K_u(P')\le\widehat K_u(P)$ evaluated in the old build, because the residents of $u$ have only decreased except for arrivals of type~\ref{ex:1} or~\ref{ex:2}, which add nothing. So $u$ is retained again. The left side of~\eqref{eq:acc1} or~\eqref{eq:acc2} has not increased and the offer is accepted. The new group is nonempty by the precondition~\eqref{eq:post2} or~\eqref{eq:post4a} in the new build, and $W'\subseteq W$ by the restriction to stored supports. Adding $W'$, its small neighborhood and $X$ preserves both inclusions. Under~\ref{ex:2} no $\cLk$ resident of any $X$ was lost, so all groups are reproduced exactly.

\paragraph{The two entries.}
The number of acceptances in substep~(i) does not decrease. On equality the same offers are accepted and the relevant residents on the targets $X$ can only have decreased. If their number is also equal, every old $\cLk$ resident is still present with all its old supports, so all groups and pivots coincide. Case~\ref{ex:1} removes a relevant resident from $X$ and therefore already increases this entry.

Now suppose the entries of substep~(i) agree. In case~\ref{ex:2} the number of residents on pivots drops by one and the first coordinate of the entry for substep~(ii) increases. Otherwise the residents of all group members can only have decreased, and equality of the entry implies that they, and hence the offers of substep~(iii), are unchanged.

\paragraph{Interactions between the levels.}
The preceding arguments cover the situations specific to having two intermediate levels.
\begin{itemize}
\item An $\cLa$ job may later move onto a machine $X$ that was selected in Step~4b, either directly or as a support in a subsequent Step~4a. Its origin lies outside the set $\hNa$ frozen in that Step~4b, so $\tr{1}{X}{\hNa}$ is unchanged, and the $\cLb$, $\cH$ and $\cB$ residents counted for $X$ are unaffected.
\item A member of a group in Step~4a may be an earlier \lab{B2} target. It is treated like any other support. In particular a move of type~\ref{ex:2} inside that group changes neither the trapped $\cS$ load nor the relevant residents at the earlier \lab{B2} substep.
\item In substep~(iii) an $\cS$ job may move from a group member onto a selected target $X$ of the same scan. The origin is outside $\hF$, so $\tr{\cS}{X}{\hF}$ is unchanged during the replay of the scan.
\item A light job leaving a machine promoted in Step~4a or~4b does not alter the promotion, as shown above.
\end{itemize}

\subsection{Thresholds and conclusion}

In Step~8 the offers $(j,i)$ under consideration agree, and so do the terms $d_i+\trc{\cH}{i}$ by~\ref{obs:trap}. Let $\rho_i$ be the old maximum at $i$. No ordinary big job of rank at most $\rho_i$ has entered $i$, so for each rank $\rho\le\rho_i$ the ordinary big residents of rank at most $\rho$ form a subset of the old ones. For an offer with old stopping rank $\rho^*>0$, the sum accumulated before adding the resident of rank $\rho^*$ was at most $T$ and is still at most $T$. Hence no stopping rank decreases, and neither does any $\rho_i$. If $\sum_i\rho_i$ is unchanged, every $\rho_i$ is unchanged. Then $N_8$ can only decrease, and if it is unchanged the activated residents and all bans agree. Huge residents do not enter this computation. This includes the case where an ordinary big job $j_*$ activated here starts a path whose last, huge job returns to the origin of $j_*$.

\begin{proof}[Proof of Proposition~\ref{prop:progress}]
By the case analysis, at the first index $s\le\sigma$ at which the signatures differ the new entry is larger, where a termination of the new build in Step~1 counts as such a difference. Suppose all entries before $\sigma$ agree and the new build executes substep $\sigma$. Then the old targets, groups or thresholds are reproduced as far as the first coordinate is concerned, or that coordinate has increased. In the former case $j_*$ is missing from the residents counted negatively at its origin. The only departure that adds a counted resident in the same substep is~\ref{ex:2}, which increases the first coordinate. So the entry at $\sigma$ is strictly larger. The old build did record an entry at $\sigma$. Therefore the new signature is strictly larger.
\end{proof}

\section{Termination and running time}\label{sec:time}

We return to the original units of the input. Running the search \emph{at target $D$} means running it on the scaled sizes $46p_j/D$. If $J=\emptyset$, the empty schedule is optimal and there is nothing to prove, so we assume $J\neq\emptyset$. Then $p_{\max}:=\max_j p_j\le\CLP\le p(J)\le|J|\,p_{\max}$.

\subsection{Counting signatures}

Every coordinate of a signature entry is an integer between $-|J|$ and $|M||J|+1$. A build that returns a move within $\Lambda$ phases has a signature of at most $19\Lambda+1$ entries and at most $37\Lambda+1$ coordinates. The number of possible signatures is therefore at most
\[
  (19\Lambda+1)\,(2|M||J|+3)^{37\Lambda+1}=n^{O(\Lambda)} .
\]
By Proposition~\ref{prop:progress} the signatures of consecutive builds of one insertion strictly increase, whether or not the LP is feasible. Hence, in any insertion whose builds are limited to $\Lambda$ phases, at most $n^{O(\Lambda)}$ moves are executed. The stored acceptance lists influence which moves are chosen, but the bound depends only on the numerical signatures. Each phase performs a number of arithmetic operations and set operations polynomial in $n$.

\subsection{The integrality gap}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
Run the search at target $D=\CLP$ with $\eps=0$. By Proposition~\ref{prop:depth} every build returns a move within $|M||J|+1$ phases. Only finitely many signatures of that length exist, so each insertion ends after finitely many builds with the root placed. After $|J|$ insertions all jobs are assigned and every machine has load at most $(84/46)\CLP=(42/23)\CLP$. Finally $11/6-42/23=(253-252)/138=1/138$. This argument uses only finitely many sums and comparisons of real numbers.
\end{proof}

\subsection{Trials at a fixed target}

For $\eps>0$ and a target $D\ge p_{\max}$, a \emph{trial} runs the search at $D$ with slack $\eps$ and with each build limited to the $\Lambda$ phases given by~\eqref{eq:cap}. The trial \emph{rejects} as soon as some frontier $U$ is empty or some build completes $\Lambda$ phases without returning a move. Otherwise it \emph{succeeds} and returns the final assignment.

\begin{lemma}\label{lem:trial}
Let $0<\eps\le1$ and $D\ge p_{\max}$.
\begin{enumerate}[label=(\alph*)]
\item If the trial succeeds, the returned schedule has makespan at most $\frac{84+\eps}{46}\,D$.
\item If $D\ge\CLP$, the trial succeeds.
\item The trial performs $n^{O(\Lambda)}=n^{O((1/\eps)\log n)}$ arithmetic operations.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds because the assignment is valid throughout. For (b), the LP~\eqref{eq:clp} is feasible for every $D\ge\CLP$, and Proposition~\ref{prop:depth} excludes both reasons for rejection. For (c), there are at most $|J|$ insertions, each executing $n^{O(\Lambda)}$ moves and at most one rejected build, and $\Lambda\le2+\ceil{282/\eps}\ceil{\log_2(3|M|+1)}=O\bigl((1/\eps)\log n\bigr)$.
\end{proof}

For $D<\CLP$ a trial may succeed or reject, and success need not be monotone in $D$.

\subsection{One-sided bisection}

Let $D_0<D_1<\dots<D_N$ be candidate targets with $D_0\ge p_{\max}$ and $D_N\ge\CLP$, and let $k^*$ be the least index with $D_{k^*}\ge\CLP$. The following procedure searches for a successful trial of small index.
\begin{center}
\begin{tabular}{@{}l@{}}
$\mathit{lo}\gets0$,\quad $\mathit{hi}\gets N$,\quad $\mathit{best}\gets\text{none}$\\
\textbf{while} $\mathit{lo}\le\mathit{hi}$ \textbf{do}\\
\quad $k\gets\floor{(\mathit{lo}+\mathit{hi})/2}$; run the trial at $D_k$\\
\quad \textbf{if} the trial rejects \textbf{then} $\mathit{lo}\gets k+1$\\
\quad \textbf{else} $\mathit{best}\gets(k,\ \text{returned schedule})$,\quad $\mathit{hi}\gets k-1$\\
\textbf{return} $\mathit{best}$
\end{tabular}
\end{center}

\begin{lemma}\label{lem:bisect}
The procedure performs $O(\log(N+2))$ trials and returns an index $k\le k^*$ together with the schedule of a successful trial at $D_k$.
\end{lemma}
\begin{proof}
We maintain the invariant that $\mathit{lo}\le k^*$ and that either $\mathit{hi}\ge k^*$ or $\mathit{best}$ holds an index at most $k^*$. It holds initially. If the trial at $D_k$ rejects, then $k<k^*$ by Lemma~\ref{lem:trial}(b), so $k+1\le k^*$. If it succeeds and $k>k^*$, then the new value $k-1$ of $\mathit{hi}$ is at least $k^*$; if $k\le k^*$, then $\mathit{best}$ holds such an index. When the loop ends, $\mathit{hi}<\mathit{lo}\le k^*$, so the second alternative holds. Each iteration halves the range.
\end{proof}

\subsection{Proof of the algorithmic guarantee}

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Let $q$ be the product of the denominators of the sizes $p_j$. The numbers $\tilde p_j=qp_j$ are positive integers of bit length polynomial in $|\cI|$. Every subset sum of the $\tilde p_j$ is an integer, so $\tilde D^*=q\,\CLP$ is an integer in $[\max_j\tilde p_j,\ \sum_j\tilde p_j]$. Apply the bisection with slack $\eps$ to the targets $D_k=(\max_j\tilde p_j+k)/q$ for $k=0,\dots,N$, where $N=\sum_j\tilde p_j-\max_j\tilde p_j$. Then $D_{k^*}=\CLP$. By Lemmas~\ref{lem:trial}(a) and~\ref{lem:bisect} the output has makespan at most $\frac{84+\eps}{46}\,D_k\le\frac{84+\eps}{46}\,\CLP$.

The number of trials is $O(\log(N+2))=O(|\cI|)$, and each costs $n^{O((1/\eps)\log n)}$ arithmetic operations. Every numerical test in a trial compares the total size of some set $C$ of jobs with one of the parameters $\omega\in\{T,\thS,\tha,\thb,23,\Rh,\Kup\}$, that is, $46\sum_{j\in C}\tilde p_j$ with $\omega\,qD$. For fixed rational $\eps$ the parameter $\omega$ is a fixed rational, and no numerical quantity is accumulated over builds. Every operation therefore takes time polynomial in $|\cI|$, and the total running time is $n^{O_\eps(\log n)}\cdot\poly(|\cI|)$.

For the bound on the number of arithmetic operations, use the geometric grid $D_k=p_{\max}(1+\eps/200)^k$, $k=0,\dots,N$, where $N$ is least with $D_N\ge|J|\,p_{\max}$, and run all trials with slack $\eps/2$. Since $(1+\eps/200)^{\ceil{200/\eps}}\ge2$, we have $N=O\bigl((1/\eps)\log(|J|+1)\bigr)$. Lemma~\ref{lem:bisect} yields some $k\le k^*$. If $k^*=0$ then $D_0=p_{\max}=\CLP$, and otherwise $D_{k^*}=(1+\eps/200)D_{k^*-1}<(1+\eps/200)\CLP$. The makespan is thus at most
\[
  \frac{84+\eps/2}{46}\Bigl(1+\frac{\eps}{200}\Bigr)\CLP
  =\frac{84+\frac{23}{25}\eps+\frac{\eps^2}{400}}{46}\,\CLP
  \le\frac{84+\eps}{46}\,\CLP .
\]
Building the grid and performing $O(\log(N+2))$ trials takes $n^{O_\eps(\log n)}$ arithmetic operations in total.
\end{proof}

In both variants the search inspects only the sizes and eligibility sets. The example $\eps=1/100$ gives $(84+1/100)/46=8401/4600$.

\section{Computational checks and Lean~4 formalization}\label{sec:verif}

As an independent check of the analysis we provide the program \texttt{verify\_42\_23.py}, which uses only the Python standard library and exact rational arithmetic. It carries out the following checks.

\paragraph{Reachable states and margins.}
An abstract automaton follows a single machine through the substeps of a phase, in order and over arbitrarily many phases, and records every reachable combination of mark level, role, debts and credits. There are $97$ such states. For each state the program minimizes the margin $z(R)+\Delta_i-Y_i-\he$ in the relaxation of Section~\ref{sec:prices}. The minimization is joint over $\eps\in[0,1]$, over $d\ge0$ and over all real job sizes: for every pattern, every assignment of ordinary big jobs to the linear pieces of $w_{\cB}$ and every linear piece of $Y(d)$, an exact simplex solver minimizes the margin with $\eps$ and $d$ as variables. This computation uses neither Lemmas~\ref{lem:bigsum} and~\ref{lem:split} nor Lemma~\ref{lem:lip}. The least margin is $0$, and $14$ states have margin $0$ at $\eps=0$. The same method confirms that the maximum of $z(C)-Y(d)$ over unexposed configurations is $0$ and that every entry of Table~\ref{tab:floors} is valid on $[0,1]$. Each of twelve perturbations of size $1/100$, applied to the transfers and to the requirement outside $\NH$, produces a negative margin, as does charging $\tHF$ for an $\cLb$ witness.

\paragraph{Exposures and bisection.}
An exhaustive enumeration of the ways in which the exposures of one pair $(i,C)$ can be settled confirms the bound of three in Lemma~\ref{lem:three}. The program also checks the growth rate and the cap~\eqref{eq:cap}, and runs the bisection on all $511$ outcome patterns over nine candidate targets in which trials below the optimum succeed or fail arbitrarily.

\paragraph{Executions of the search.}
The search of Section~\ref{sec:alg} is implemented and run on $789$ instances, spread over five values of $\eps$ in $[0,1]$. At every inspection the program checks the balance of each marked machine and that its state belongs to the $97$ enumerated ones. After every move it checks that the signature has increased and that equal prefixes correspond to equal states. When an LP solution is supplied, for checking only, it also verifies Lemmas~\ref{lem:Y}, \ref{lem:three}, \ref{lem:outside}, \ref{lem:q0} and~\ref{lem:mass}. The instances include hand-built examples just above each tight inequality, examples in which an indebted \lab{HH} machine is reused, chains that require several rebuilds, an instance in which one pair $(i,C)$ is exposed three times, a path returning to its origin, random fractional LP solutions and heavily loaded infeasible assignments. The runs execute $591$ rebuilds, reach phase index $4$ and up to $16$ rebuilds in one insertion, and visit $42$ of the $97$ states, among them all $14$ tight ones. Finally, both outer searches are run end to end on small rational inputs.

These executions test the implementation and the correspondence between the search and the case analysis. The general statements rest on the proofs.

\paragraph{Lean~4.36.0 formalization (\textnormal{\texttt{lean4/}}).}
Theorem~\ref{thm:main}(i) (the $\eps=0$ integrality gap bound) and the three-exposure bound (Lemma~\ref{lem:three}) are formalized end-to-end in Lean~4.36.0 with Mathlib (\texttt{v4.36.0}), spanning $17$ source files and $14{,}272$ lines in \texttt{RestrictedAssignment42\_23/}. Part~(ii) of Theorem~\ref{thm:main} and the $\eps>0$ running-time analysis are not formalized in Lean~4. An unrestricted instance is represented directly over arbitrary finite types \texttt{I}, \texttt{J} with positive real processing times \texttt{p : J \ensuremath{\to} \ensuremath{\mathbb{R}}} and nonempty eligibility sets \texttt{E : J \ensuremath{\to} Finset I}, and the headline declaration in \texttt{RestrictedAssignment42\_23/MainTheorem.lean} has signature
\begin{quote}\small\ttfamily
theorem restricted\_assignment\_clp\_gap\_42\_23\\
\hspace*{1.5em}\{I J : Type*\} [Fintype I] [Fintype J] [DecidableEq I] [DecidableEq J]\\
\hspace*{1.5em}(inst : Instance I J) (D : \ensuremath{\mathbb{R}}) (hD : 0 < D) :\\
\hspace*{1.5em}CLPFeasible inst D \ensuremath{\to} HasSchedule inst ((42 / 23 : \ensuremath{\mathbb{R}}) * D)
\end{quote}
The script \texttt{verify\_lean.sh} checks four gates: (1) a source scan confirming zero forbidden constructs (\texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{extern}, \texttt{ofReduceBool}, \texttt{trustCompiler}, \texttt{opaque}, \texttt{partial}, or \texttt{set\_option}); (2) a clean zero-warning build (\texttt{lake --wfail build}, $2{,}152$ jobs); (3) \texttt{\#print axioms} across all $225$ public theorems confirming that every declaration depends solely on a subset of \texttt{[propext, Classical.choice, Quot.sound]}; and (4) independent kernel replay via \texttt{lake env leanchecker --fresh RestrictedAssignment42\_23.MainTheorem}. Key supporting public theorems include \texttt{norm\_schedule\_of\_clp}, \texttt{insert\_terminates}, \texttt{runBuild\_sig\_lt}, \texttt{runBuild\_returns\_move}, and \texttt{three\_visit\_exposure\_bound}.

\section{Concluding remarks}\label{sec:concl}

We have shown that the integrality gap of the configuration LP for restricted assignment is at most $42/23$. The improvement over $11/6$ is small, and a substantial gap remains relative to the classical lower bound of $3/2$ as well as the recent $27/16$ lower bound of~\cite{Jansen2027clp}. Remark~\ref{rem:tight} suggests that further progress with the present kind of search needs a different way of sharing costs among machines. It also remains open whether a schedule of makespan $(2-\delta)\OPT$, for some constant $\delta>0$, can be found in polynomial time.

{\small
\bibliographystyle{plainnat}
\bibliography{refs}
}

\end{document}